\documentclass[11pt,letterpaper,onecolumn]{article}
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.04in,headheight=14pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{164B5B}
\usepackage[colorlinks=true,allcolors=ink,bookmarksopen=true]{hyperref}
\hypersetup{pdftitle={Four Results on Proof Degree and Additive Structure in Subset Sum},pdfsubject={Proof complexity},pdfkeywords={Subset Sum, sum of squares, proof complexity, knapsack, generalized arithmetic progressions},pdfauthor={Dimche Kostadinov}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\widetilde{\mathbb E}}

\newcommand{\logg}{\log_2}
\newcommand{\lead}[1]{\textbf{#1.}\enspace}
\newcommand{\refurl}[2]{\href{#1}{#2}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{bracehtipdownleft}{23DF}
\pdfglyphtounicode{bracehtipdownright}{200B}
\pdfglyphtounicode{bracehtipupleft}{200B}
\pdfglyphtounicode{bracehtipupright}{200B}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi
\newcommand{\eq}{\mathcal L}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Four Results on Proof Degree and\\[3pt] Additive Structure in Subset Sum\par}
\vspace{7pt}
{\large Complete gaps, two targets in one gap, the order of digits, and progression covers\par}
\vspace{11pt}
{\large Dimche Kostadinov}\footnote{Independent researcher, Zurich, Switzerland. This work was done in a private capacity. Appendix~\ref{app:status} states what has been checked, by whom and how, and describes the use of AI tools.}\\[3pt]
{\small December 2026}
\end{center}
\vspace{4pt}

\begin{abstract}
\noindent \textsc{Subset Sum} asks whether some of \(n\) given positive integers add up to a target \(T\). When the answer is no, one can ask how hard that is to \emph{prove}. This paper studies the smallest degree of a sum-of-squares refutation of the single equation \(\sum_i w_ix_i=T\) over bits, and asks which features of the numbers determine it. It collects four results. Each isolates a natural candidate and shows what it does and does not determine.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item[\textbf{I.}] \emph{A count determines the degree.} If all subsets of size \(j\) lie below the target and all subsets of size \(j+1\) above it, the degree is exactly \(\min\{n+1,\ 2\min(j,n-1-j)+4\}\). The maximum degree \(n+1\) occurs precisely for such gaps at the central sizes.
\item[\textbf{II.}] \emph{The comparisons do not determine the degree.} For a fixed list of fourteen integers, the targets \(228233\) and \(228234\) lie between the same two attainable sums, so every subset is on the same side of both. Their degrees are six and eight. The same happens at every even budget \(2q\ge6\) and every length \(n\ge2q+8\).
\item[\textbf{III.}] \emph{The order of the digits changes the degree.} A clique--coloring contradiction packed into one equality has degree exactly \(2k+4\). Moving one digit to the lowest place gives degree at most eight. Both versions still need superpolynomially many nodes in a branching proof.
\item[\textbf{IV.}] \emph{The equalities do not determine the geometry.} Two lists of \(n\) odd integers can have exactly the same coincidences among subset sums, and among all sums with coefficients up to \(2^{n^{1/4}}\), while one lies in a rank-two arithmetic progression of volume \(2^{0.51n+o(n)}\) and the other needs volume \(2^{n-o(n)}\).
\end{enumerate}
The parts can be read independently. They are ordered so that each one removes an explanation that the previous one made plausible. Section~\ref{sec:guide} is a reading guide. Appendix~\ref{app:status} states exactly what has been checked by computation and in the Lean proof assistant, and what has not.
\end{abstract}

\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}

\clearpage
\section{Overview and reading guide}\label{sec:guide}

\subsection{The question}
Fix positive integers \(w_1,\ldots,w_n\) and a target \(T\) that is not a subset sum. The equation
\[
   g(x)=\sum_{i=1}^n w_ix_i-T=0 ,\qquad x\in\{0,1\}^n,
\]
has no solution. A \emph{sum-of-squares refutation of degree \(d\)} is a certificate of this fact: an identity
\[
  -1=\sum_i f_i(x)^2+h(x)\,g(x)\qquad\text{valid for all }x\in\{0,1\}^n,
\]
with real polynomials \(f_i\) of degree at most \(\lfloor d/2\rfloor\) and a multiplier \(h\) of degree at most \(d-1\). If \(g\) had a zero on the cube, the right side would be nonnegative there, which is impossible. The \emph{degree} of the instance is the least \(d\) for which such an identity exists. It is at most \(n+1\), and a refutation of degree \(d\) can be found by a semidefinite program of size \(n^{O(d)}\). A large degree means that this general method fails on the instance. A classical theorem of Grigoriev~\cite{G} shows that degree about \(n\) is needed when all weights are equal and the target is a half-integer near \(n/2\).

All four parts concern this single equation, or the additive structure of the list behind it. They do not concern running times of algorithms. A companion paper~\cite{K5} collects four algorithmic results on the same problem.

\subsection{Four candidates for what determines the degree}
What makes one instance need a high degree and another a low one? Each part tests one answer.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.75cm}p{3.9cm}p{4.9cm}p{4.5cm}@{}}
\toprule
Part & What is held fixed & What happens & Conclusion\\
\midrule
I & The sizes of the subsets on each side of the target, when two whole layers are separated & The degree is an explicit function of the position \(j\) of the gap & In a complete gap, a single count determines the degree\\
II & The list, and the side of the target on which every subset lies & The degree changes from \(2q\) to \(2q+2\) inside one gap between attainable sums & The degree depends on arithmetic, not only on comparisons\\
III & The Boolean equations, the variables and the radices of a packed equality & The degree drops from \(2k+4\) to at most \(8\) when one digit moves; tree size stays large & The degree depends on the encoding of the same contradiction\\
IV & Every coincidence of sums with coefficients up to \(2^{n^{1/4}}\) & The smallest covering progression changes from volume \(2^{0.51n}\) to \(2^{n}\), up to \(2^{o(n)}\) & Equalities do not determine the additive geometry of the list\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={draw=ink,rounded corners=3pt,align=center,inner sep=5pt,text width=4.3cm,fill=ink!5},
  mid/.style={draw=black!60,rounded corners=3pt,align=center,inner sep=6pt,text width=3.5cm,fill=black!4},
  arr/.style={->,black!60}]
\node[mid] (m) at (0,0) {\textbf{One equation}\\ \(\sum_i w_ix_i=T\), no solution in bits};
\node[box] (a) at (-5.3,1.75) {\textbf{Part I}\\ whole layers separated:\\ the degree is a formula in \(j\)};
\node[box] (b) at (5.3,1.75) {\textbf{Part II}\\ same comparisons,\\ two different degrees};
\node[box] (c) at (5.3,-1.75) {\textbf{Part III}\\ same rows, one digit moved:\\ degree \(2k+4\) versus \(\le 8\)};
\node[box] (d) at (-5.3,-1.75) {\textbf{Part IV}\\ same equal sums,\\ different progression covers};
\draw[arr] (m) -- (a); \draw[arr] (m) -- (b); \draw[arr] (m) -- (c); \draw[arr] (m) -- (d);
\draw[arr,dashed] (a) -- node[above,font=\scriptsize,text=black!70]{contrast} (b);
\end{tikzpicture}
\caption{How the parts relate. The dashed arrow marks the contrast between Parts~I and~II. Part~III also uses the formula of Part~I once, as a cross-check. No proof depends on another part.}
\label{fig:map}
\end{figure}

\subsection{The ideas, in the order in which they appear}

\lead{A count can determine everything (Part I)} Suppose every set of \(j\) items is too light and every set of \(j+1\) items is too heavy. Then the sign of \(g\) on a subset depends only on its size, as it does for equal weights. Part~I shows that the degree is then the same as for equal weights, and gives it exactly, for every position of the gap. The top degree \(n+1\) is characterized without any assumption: it occurs only in such gaps at the central sizes. The proof reduces the top degree to one linear test, computes the signature of a bilinear form from the signs of \(g\), and recognizes the extremal case as equality in a classical bound on antichains.

\lead{The comparisons are not enough (Part II)} Part~I suggests that the degree might depend only on which subsets lie below the target and which above. Part~II shows that it does not. It gives fourteen integers and two adjacent integer targets with no attainable sum between or next to them. Every subset is on the same side of both targets, and still the degrees are six and eight. The construction has ten ``head'' items built on the edges of the complete graph \(K_5\) and a ``tail'' of equal items. Only six sign patterns of the head matter. A linear test sees five independent values on them, and a quadratic test separates all six. This difference of one is what moves the degree. The change happens at an explicit irrational point inside the gap, about \(228233.6548\).

\lead{The same contradiction in two encodings (Part III)} If the degree depends on arithmetic, it may depend on how a contradiction is written into the numbers. Part~III packs a system of small Boolean equations into one equality, one equation per digit. With the long clique count in a high digit the degree is exactly \(2k+4\). With the same count in the lowest digit the degree is at most eight. The reason is that a low-degree argument can recover a high digit only at a cost that grows with the value the digit must take, while the lowest digit comes for free from the equation itself. In a branching proof system, both encodings remain hard. So a low degree is a statement about one proof system and one encoding. It is not a measure of the difficulty of the instance.

\lead{The same lesson for additive structure (Part IV)} The last part leaves proof systems and asks the analogous question about the list itself. The complete record of which sums coincide is the additive counterpart of the comparisons in Part~II. Part~IV constructs two lists with the same record, also for coefficients far larger than one, whose entries nevertheless sit very differently among the integers: one is contained in a short two-dimensional progression and the other is not close to any progression of small rank.

\subsection{How to read this paper}
Each part begins with a box that states its result in a few sentences, and then its own introduction. Each part fixes its own notation. The numbering of sections, theorems and equations runs through the whole paper. A reader interested in one result can go directly to it.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Part~I is the shortest and is the natural entry point. The linear functionals (pseudoexpectations) that appear there are the main tool of Parts~II and~III as well.
\item Part~II is the longest and the most technical. Its first two sections give the example and the construction and can be read alone.
\item Part~III uses only elementary manipulations of pseudoexpectations for its degree bounds. Its tree lower bound relies on two published theorems, which are cited where they are used.
\item Part~IV is independent of the others and uses no proof complexity.
\end{itemize}
The last section of each part states what the accompanying Lean development proves about that part. Appendix~\ref{app:checks} lists the computations, and Appendix~\ref{app:status} gives the verification status of the whole paper.

\subsection{What is not claimed}
These are statements about specific proof systems and explicit families. They are not lower bounds for algorithms, and they say nothing about the running time of \textsc{Subset Sum}. The degree is the static degree of real sum-of-squares refutations of one equation with Boolean axioms; other measures are not treated. In Part~I the exact formula assumes a complete gap; only the top degree is characterized in general. In Part~II the ordinary degrees are determined when the list is long enough relative to \(q\), as stated there, and the persistence under perturbation is proved in the text but is not part of the formal development. In Part~III the upper bound of eight is not claimed to be optimal, the tree bound is asymptotic and holds on an explicit family, and the written proof of it relies on published interpolation and circuit theorems. Part~IV is an existence statement along a sparse sequence of \(n\), obtained by a probabilistic construction. The results have not been refereed. No claim of priority is made beyond what each part states about related work.

\clearpage
\part{A Count Determines the Degree: Complete Gaps}\label{part:gaps}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\textbf{Part I in brief.} Consider a positive weighted Boolean equality on \(n\) variables. We characterize exactly when a static real sum-of-squares refutation requires the maximum finite degree \(n+1\). This occurs precisely when two consecutive cardinality layers, at one of at most three central positions, lie strictly on opposite sides of the target. We call such a separation of whole consecutive layers a complete gap. We determine the exact degree in every complete gap, including those away from the centre. The proof computes the signature of a bilinear form from the signs of the residuals on the cube. Pairing subsets that differ on a lightest item turns the extremal signature condition into equality in an antichain bound.}}
\bigskip

\section{When a count determines proof degree}\label{G:sec1}
Seven items have weights \(30,31,\ldots,36\). No subset sums to 50 or to 80. For 50 the largest singleton weighs 36 and the smallest pair weighs 61. For 80 the corresponding gap is between the largest pair at 71 and the smallest triple at 93. Both contradictions follow from counting items. The least algebraic proof degrees are six and eight.

Let \(n\ge2\), let \(0<w_1\le\cdots\le w_n\) be real and write \(g(x)=w\cdot x-T\). The axioms are \(g=0\) and \(x_i^2=x_i\). Let \(D\) be the least total degree of a static real sum-of-squares (SoS) refutation, with \(D=\infty\) for attainable \(T\). Define
\[
 a_j=\sum_{i=1}^j w_i,\qquad b_j=\sum_{i=n-j+1}^n w_i,\qquad a_0=b_0=0 .
\]
A \emph{complete gap at \(j\)} means \(0\le j<n\) and \(b_j<T<a_{j+1}\). Every \(j\)-set lies below the target and every \((j+1)\)-set above it.

\begin{theorem}[Maximum degree]\label{G:max}
The largest finite value of \(D\) is \(n+1\). It occurs exactly when there is a complete gap at one of the indices
\[
 n=2q:\quad q-1,q
 \qquad\qquad
 n=2q+1:\quad q-1,q,q+1.
\]
\end{theorem}
\begin{theorem}[Every complete gap]\label{G:gap}
In a complete gap at \(j\),
\[
 D=\min\{n+1,\ 2\min(j,n-1-j)+4\}.
\]
\end{theorem}
A gap between consecutive attainable values need not separate whole layers. 

\lead{Idea of the proof} There is just one linear test left after eliminating all multiples of the equation allowed at degree \(n\). On a square, the test is a quadratic form. We track how its signature changes under a degree restriction. At an extremum, the sets that cross the target when the lightest item is added must form an entire cardinality layer.

\section{Testing the top degree by a signed reciprocal}\label{G:sec2}
We identify a point of the cube with its support. Let \(V_d\) be the real multilinear polynomials of degree at most \(d\) on that cube, with \(V_{-1}=0\). A refutation through degree \(d\) is an identity of functions
\[
 -1=\sum_i f_i^2+g h,\qquad
 f_i\in V_{\lfloor d/2\rfloor},\quad h\in V_{d-1}.
\]
This convention agrees with charging total degree before reduction. Replacing a repeated power by its multilinear representative uses Boolean axiom multiples of no higher degree.

\lead{Previous results} Grigoriev~\cite{G} proved the fractional unit-weight lower bound. Lee, Prakash, de Wolf and Yuen~\cite[Theorem 1.3]{LP} give a matching upper bound in the corresponding range. Theorem~\ref{G:gap} recovers that benchmark when all weights are equal. Our proof permits unequal coefficients and gives the converse in Theorem~\ref{G:max}. Results about the final Lasserre levels of optimization problems~\cite{KLM} and about minimum knapsack inequalities~\cite{KSZ} use different axioms and measures. Here the only non-Boolean axiom is one equality.

Assume for now that \(T\) is missing. As \(g\) never vanishes, the multilinear representative of \(-1/g\) gives \(D\le n+1\). To decide whether \(n\) suffices set
\[
 \chi(x)=(-1)^{|x|},\quad
 L(f)=\sum_x\frac{\chi(x)f(x)}{g(x)},\quad
 B(f,h)=L(fh),\quad U=V_q,\quad q=\lfloor n/2\rfloor .
\]
Alternating summation kills \(V_{n-1}\), since every monomial misses a coordinate. Thus \(gV_{n-1}=\ker L\) by dimension and the invertibility of multiplication by \(g\). The full form \(B\) is nondegenerate. Its signature, the number of positive squares minus the number of negative squares after diagonalization, is
\[
 S(g)=\sum_x\chi(x)\operatorname{sgn}g(x).
\]

\begin{lemma}\label{G:sign}
If \(B|_U\) has positive rank, then \(D=n+1\) exactly when this restriction is semidefinite, in either orientation.
\end{lemma}
\begin{proof}
If the restriction is indefinite, scale a square to have \(L\)-value \(L(-1)\), taking zero if that value vanishes. The remainder belongs to \(gV_{n-1}\), giving degree at most \(n\). Otherwise orient \(L\) to be nonnegative on squares in \(U\). Then \(L(1)>0\). Indeed if \(L(1)=0\), for every monomial \(x_A\in U\) the two idempotents \(x_A\) and \(1-x_A\) have zero mass. Cauchy--Schwarz makes every row of the restricted form zero, a contradiction. Applying \(L\) now excludes a degree-\(n\) identity.
\end{proof}

\section{The signature lost on restriction}\label{G:sec3}
We compute the radical and the part of the signature that disappears when passing from the full cube to \(U\). Orthogonality in this section is with respect to \(B\).

\begin{lemma}\label{G:rank}
One has \(U^\perp=gV_{n-q-1}\) and
\(K=U\cap U^\perp=gV_{q-1}\). In particular
\(\operatorname{rank}(B|_U)=c:=\binom nq\).
\end{lemma}
\begin{proof}
The first identity follows by alternating summation and complementary dimensions. For even \(n\), \(gV_{n-q-1}\subset U\), giving the second. For odd \(n\) we must show that if \(f\in V_q\) and \(gf\in V_q\), then \(f\in V_{q-1}\).

On the vector space with orthonormal basis the \(j\)-subsets let
\[
 A_j e_S=\sum_{i\notin S}e_{S\cup\{i\}}.
\]
The coefficient of any off-diagonal replacement cancels in
\(A_j^\top A_j-A_{j-1}A_{j-1}^\top=(n-2j)I\). The diagonal counts \(n-j\) additions and \(j\) deletions. Thus \(A_j\) is injective for \(2j<n\), in agreement with the inclusion-matrix rank theorem~\cite{Gottlieb}. Replacing each summand by \(w_i e_{S\cup\{i\}}\) conjugates the map by the invertible diagonal changes \(e_S\mapsto(\prod_{i\in S}w_i)e_S\) on the two levels.

This weighted map takes the top component of \(f\) to the degree-\((q+1)\) part of \(gf\). Injectivity at \(n=2q+1\) proves the claim. Finally subtract \(\dim V_{q-1}\) from \(\dim V_q\).
\end{proof}

\begin{lemma}\label{G:constant}
There is a constant \(\kappa_n\) depending only on \(n\) such that
\(\operatorname{sig}(B|_U)=S(g)-\kappa_n\).
\end{lemma}
\begin{proof}
A basis of the isotropic space \(K\) can be paired with dual vectors under the nondegenerate form \(B\). Subtracting half the Gram matrix of those dual vectors times the original basis makes their span isotropic as well. Each pair then contributes one sign of each kind. What remains is \(K^\perp/K\), the orthogonal direct sum of \(U/K\) and \(U^\perp/K\).

In even dimension the latter summand is zero. In odd dimension it is \(V_q/V_{q-1}\) under multiplication by \(g\), with form
\[
 (f,h)\longmapsto\sum_x \chi(x)g(x)f(x)h(x).
\]
Its target term vanishes since \(2q=n-1\). For every positive weight vector choose a missing target, for example \(-1\). Lemma~\ref{G:rank} gives nondegeneracy on the quotient. Continuity on the connected positive orthant makes the signature constant.
\end{proof}

\section{Equality in an antichain bound}\label{G:sec4}
First calibrate the constant using two symmetric examples. At unit weights and \(T=j+1/2\), the full signature is
\[
 S_j=-2\sum_{a=0}^j(-1)^a\binom na=-2(-1)^j\binom{n-1}{j}.
\]
The two values \(S_{q-1}\) and \(S_q\) differ in absolute distance by \(2\binom nq=2c\). The restricted signature has magnitude at most \(c\), by Lemma~\ref{G:rank}. Lemma~\ref{G:constant} therefore forces these examples to the endpoints of that range. In particular
\[
 \kappa_n=\frac{S_{q-1}+S_q}{2},\qquad
 D=n+1\ \Longleftrightarrow\ S(g)\in\{S_{q-1},S_q\}.
 \tag{1}
\]
The second assertion uses Lemma~\ref{G:sign}. In fact the two inertia indices at any missing target are \((c+S(g)-\kappa_n)/2\) and \((c-S(g)+\kappa_n)/2\).

\lead{The crossing family} Write \(w(A)=\sum_{i\in A}w_i\), distinguish a lightest item of weight \(u=w_1\), and define
\[
 \mathcal A=\{A\subseteq\{2,\ldots,n\}:\ T-u<w(A)<T\}.
\]
Pairing sets with and without item 1 gives
\(S(g)=-2\sum_{A\in\mathcal A}(-1)^{|A|}\).
A strict inclusion adds at least \(u\), so \(\mathcal A\) is an antichain. Both endpoints are strict. Equality at the left endpoint gives a hit after adding item 1, and equality at the right gives a hit before adding it. Neither occurs for a missing target.

\begin{lemma}\label{G:chain}
For a parity \(p\in\{0,1\}\) and an antichain \(\mathcal F\) on \(N\ge1\) elements,
\[
 \sum_{A\in\mathcal F}(-1)^{|A|-p}
 \ \le\ \max_{0\le a\le N,\ a\equiv p\bmod 2}\binom Na .
\]
Equality requires a complete maximizing level of parity \(p\).
\end{lemma}
\begin{proof}
A uniform permutation gives a maximal chain. It hits a given set \(A\) with probability \(1/\binom N{|A|}\) and hits at most one member of \(\mathcal F\). This is Lubell's chain proof~\cite{Lubell}. It bounds the number of members of parity \(p\) by the displayed maximum. Equality in the signed bound excludes all opposite-parity members, confines all hits to maximizing levels and forces every chain to hit.

Two permutations differing by an adjacent swap change only one set of their chains. If the hit changes, both hits therefore have that same rank. As adjacent swaps connect all permutations, the hitting rank is constant. In particular, even if two ranks tie for the parity maximum, taking only part of each cannot attain equality. A change of rank along a path of adjacent swaps would force one edge on that path to change the rank. Each set of that rank lies on some chain, so the whole level belongs to the family.
\end{proof}

\section{From a full level to the exact degree}\label{G:sec5}
\begin{proof}[Proof of Theorem~\ref{G:max}]
On \(N=n-1\) elements, the ranks of largest binomial coefficient for the two parities are \(q-1,q\) if \(n=2q\). If \(n=2q+1\), rank \(q\) is maximal in its parity, and \(q-1,q+1\) tie in the other. Equation (1) and Lemma~\ref{G:chain} therefore characterize degree \(n+1\) by \(\mathcal A\) being exactly one of these levels.

If every \(j\)-set outside item 1 crosses upon adding it, those sets are below \(T\) and their extensions by 1 are above. For a \(j\)-set containing item 1, exchange it for an unused outside item. The weight does not decrease, so the original set was below \(T\). A \((j+1)\)-set avoiding item 1 extends some outside \(j\)-set by a weight at least \(u\), so is above \(T\). These arguments apply whenever the respective sets exist.

Conversely a complete gap makes every outside \(j\)-set cross. The antichain can contain nothing else, since every other set is comparable to some \(j\)-set. A complete gap already guarantees the target is missing. Finally the unit examples show that the maximum is attained.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{G:gap}]
Complement all variables if necessary to put \(k=\min(j,n-1-j)\) on the lower side. This preserves degree. We give both bounds.

\emph{Upper bound.} Set \(d=k+2\). If no refutation through \(2d\) exists, there is a functional \(F\) on \(V_{2d}\) with \(F(1)=1\), nonnegative on squares from \(V_d\), annihilating \(gV_{2d-1}\). Indeed the Gram map is onto by splitting monomials. In the basis of sign characters a positive multiple of the identity maps to 1. Thus 1 is interior to the square cone. Separate \(-1\) from the sum of the open interior and the subspace of equation multiples. The separating functional vanishes on that subspace and is strictly positive at 1.

For any \((k+1)\)-set \(A\), testing against \(x_A=\prod_{i\in A}x_i\) gives
\[
 0=(w(A)-T)F(x_A)+\sum_{i\notin A} w_i F(x_{A\cup\{i\}}).
\]
Each monomial is an idempotent of degree at most \(d\). All displayed coefficients are positive, hence \(F(x_A)=0\). Descending through smaller sets, the higher terms are already zero and \(w(A)-T\ne0\). This gives \(F(1)=0\), impossible.

\emph{Lower bound.} If \(n\ge2k+3\), retain any \(2k+3\) variables and set all others to zero. The complete gap persists. It is maximal in the restricted odd dimension by Theorem~\ref{G:max}, giving \(2k+4\). Restriction cannot raise degree. For smaller \(n\), necessarily \(n=2k+1\) or \(2k+2\), so Theorem~\ref{G:max} applies directly. Combine with \(D\le n+1\).
\end{proof}

\section{Examples and scope}\label{G:sec6}
For the seven weights of the introduction, the three indicated targets give the following values. Strict separation of the endpoints is the only test needed in these examples.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Target & \(j\)& \(b_j\) & \(a_{j+1}\)& Degree \\
\midrule
50&1&36&61&6\\
80&2&71&93&8\\
112&3&105&126&8\\
\bottomrule
\end{tabular}
\end{center}
\lead{Checking the endpoints directly} Take \(w_i=n^4+i\) for \(1\le i\le n\) and \(j=\lfloor n/2\rfloor\). Subtracting the sum of the largest \(j\) offsets from that of the smallest \(j+1\) gives
\[
 a_{j+1}-b_j=n^4+\frac{(j+1)(j+2)-j(2n-j+1)}2
             =n^4+1-j(n-j-1).
\]
For \(n=8\) this gives \(b_4=16410\), \(a_5=20495\) and distance \(4085\). The target \(18459\) lies strictly between them, so Theorem~\ref{G:gap} gives degree nine. The distance counts one more than the number of interior integer targets.

For a contrasting example, take \((1,15,16,17,18,19)\) and \(T=21\). Pinning the first bit gives targets 21 and 20 on the last five items. Both lie in the complete gap \((19,31)\) with degree six. The unpinned instance is therefore infeasible and has degree at least six. The pair \(1+15\) is below 21 while \(18+19\) is above. Thus no layer boundary separates all solutions of the two strict inequalities. Theorem~\ref{G:max} excludes degree seven, giving exactly six.

Part~II exhibits fixed weights for which all comparisons survive a change of target but the degree changes. That construction is independent of the arguments here. Our criterion for the top degree concerns the sign pattern, while the formula for all degrees assumes a complete gap.

\section{What Lean proves about Part I}
 The archived Lean 4.19.0 statement \texttt{Scope18.paper07} includes both Theorems~\ref{G:max} and~\ref{G:gap}. Its definition of a complete gap quantifies over the Boolean cube. Positivity makes it equivalent to the two strict inequalities in Section~\ref{G:sec1}. The formal range \(\lfloor n/2\rfloor\le j+1,\ j\le n-\lfloor n/2\rfloor\) is precisely the parity-dependent list in Theorem~\ref{G:max}. The supplementary proofs in \texttt{FiveGaps.lean} establish the endpoint equivalence and the exact degree directly from two extremal sets. Any choice among tied weights is allowed.

\clearpage
\part{The Comparisons Do Not: Two Targets in One Gap}\label{part:two}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\textbf{Part II in brief.} For a fixed list of positive integer weights we move the target without crossing any attainable sum. All strict comparisons on the Boolean cube stay fixed, yet the minimum sum-of-squares refutation degree changes. On fourteen items the targets \(228233\) and \(228234\) have ordinary degrees six and eight, respectively. For each \(q\ge3\) we separate the even budgets \(2q\) and \(2q+2\) at every length \(n\ge2q+8\). We locate the transition exactly, obtain both ordinary degrees when \(n\ge4q+1\), and prove persistence on open sets. The construction has six possible patterns up to sign. A linear test sees only five independent values on them, while a quadratic test can isolate each pattern.}}
\bigskip

\section{The question and an example}\label{J:sec1}
For fixed \(w\), put \(g_T(x)=\sum_i w_ix_i-T\) on \(\{0,1\}^n\). Denote the least ordinary degree of a static real sum-of-squares refutation by \(D(T)\), and its least even budget by \(E(T)=2\lceil D(T)/2\rceil\), with both infinite at a hit. A gap is an open interval between consecutive attainable values.

Consider the list
\[
\begin{gathered}
94522,\ 4624,\ 112136,\ 21364,\ 174,\ 115688,\ 1072,\\
17788,\ 111262,\ 20,\ 20,\ 20,\ 20,\ 20 .
\end{gathered}
\]
There is a gap from \(228232\) to \(228236\). Each target below has 6643 subsets below it and 9741 above it. In fact the \emph{same} subsets lie on each side throughout.
\begin{center}\begin{tabular}{@{}lccc@{}}
\toprule
Target & 228233 & 228234 & 228235 \\
\midrule
Least degree & 6 & 8 & 8\\
\bottomrule
\end{tabular}\end{center}
\lead{A layer on both sides} Consider the triple of weights \(112136\), \(115688\) and \(111262\). Its sum exceeds all three targets. Three of the five weights \(20\) give a triple below all three. An entire cardinality layer therefore straddles the targets. In a complete gap each layer would lie entirely on one side. This example isolates a change of proof degree within a gap of attainable values.

\begin{theorem}\label{J:jump}
For \(q\ge3\) and \(n\ge2q+8\), some positive integer list of length \(n\) has consecutive attainable values \(T_0-2,T_0+2\) and
\[
 E(T_0-1)=2q,\qquad E(T_0)=2q+2 .
\]
The first value is the ordinary degree whenever \(n\ge4q-3\). The second is the ordinary degree whenever \(n\ge4q+1\). The separation persists on open sets of real data with both targets in one gap. Such examples exist with all subset sums distinct and can be scaled from rational data to integers, allowing the gap width to change.
\end{theorem}
For uniform weights, symmetry identifies the relevant cardinality layer~\cite{G,LP}. Here the answer depends on which values a low-degree polynomial can take simultaneously on six patterns. The location inside the gap matters even when every comparison stays fixed.

\section{The Boolean proof system and the construction}\label{J:sec2}
Write \(V_j\) for the multilinear functions of degree at most \(j\) on the relevant cube. A degree-\(d\) refutation is an identity
\[
 -1=\sum_i f_i^2+Gh,\qquad f_i\in V_{\lfloor d/2\rfloor},\qquad h\in V_{d-1}
\]
after Boolean reduction. We say order \(q\) survives when no such proof has \(d=2q\). Equivalently, a functional \(\eq\) on \(V_{2q}\) exists with
\[
 \eq(1)=1,\quad \eq(f^2)\ge0\ (f\in V_q),\quad \eq(Gh)=0\ (h\in V_{2q-1}).
\]
Indeed the Gram map on sign characters in \(V_q\) is onto \(V_{2q}\) by splitting monomials. A scaled identity maps to 1, so 1 is interior to the cone of squares and their sums. If the refutation is absent, separate \(-1\) from that open interior plus the subspace of equation multiples. Normalize the separating functional at 1. The converse follows by evaluation.

\lead{Homogenization} In spins \(s_i=2x_i-1\), append the reference term \((W-2T)s_*\), with \(W=\sum_iw_i\), to the weighted spin sum. Fixing \(s_*=1\) recovers twice the affine equation. Conversely, at budget \(2q\), multiply each monomial in a square root by \(s_*\) when its parity differs from \(q\), and do the same to make the multiplier odd. The bounds are unchanged. The identity at \(s_*=-1\) follows by simultaneous reversal. This proves equivalence at even budgets. We may flip individual signs to absorb negative coefficients.

\lead{The head and tail} Put \(m=2q-1\). Use ten head spins, indexed by the edges of \(K_5\) in the order
\[
 12,\ 13,\ 14,\ 15,\ 23,\ 24,\ 25,\ 34,\ 35,\ 45 .
\]
The tail has \(m\) spins \(t_j\). For \(-4\le d\le4\), let \(\ell_{ij}=4\) off vertex 5, \(\ell_{i5}=12\) except \(\ell_{15}=12+d\). Define
\[
 R=\begin{pmatrix}
 1&-1&0&0&0&-1&0&1&0&0\\
 1&0&-1&0&-1&0&0&1&0&0\\
 1&-1&0&0&0&0&-1&0&1&0\\
 -1&0&0&1&1&0&0&0&-1&0\\
 1&0&-1&0&0&0&-1&0&0&1
 \end{pmatrix},\qquad P_i=(78+20m)5^i .
\]
Set \(v=\ell+\sum_{i=0}^4 P_i R_i\) using zero-based rows, and
\(G=v\cdot s+20\sum_j t_j\). Below \(P_i\) the coefficient norm is at most
\(76+20m+4\sum_{a<i}P_a=P_i-2\). All head coefficients are nonzero by dominance.

Use edge \(15\) as reference, with \(v_{15}>0\). The raw list consists of the other nine absolute coefficients and the \(m\) weights 20. It is independent of \(d\). With its total \(W\), put \(T_0=(W-v_{15}(0))/2\). All lengths at zero are even and \(T=T_0-d/2\).

\section{Why only six head patterns matter}\label{J:sec3}\label{J:patterns}
\lead{Null polynomials} For \(K\in V_q\) with \(\eq(K^2)=0\), one has
\(\eq(Kf)=0\) for \(\deg f\le2q-\deg K\). Split a character of \(f\) into two factors, the first small enough to multiply \(K\) within degree \(q\) and the other of degree at most \(q\). The first factor squares to one, so the product with \(K\) remains null. Apply Cauchy--Schwarz.

\begin{lemma}
At every order at least three the five rows \(R_i s\) are null. They vanish on every actual solution as well.
\end{lemma}
\begin{proof}
Descend from the highest $P_i$. After discarding higher null rows, write the remaining equation as $PD+U$, where $D$ is the sum of four signed spins and the sum of the absolute coefficients of $U$ is at most $P-2$. The five possible values of $D$ give the identity
\[
             (D^3-4D)^2=12(D^4-4D^2).
\]
The root has degree at most three. Hence $4\eq(D^2)\le\eq(D^4)$. For any individual spin $w$, positivity on $(D^2\pm Dw)^2$ gives
\[
  |\eq(D^3w)|\le\tfrac12\bigl(\eq(D^4)+\eq(D^2)\bigr)\le\eq(D^4).
\]
Testing the remaining equation against $D^3$ yields $P\eq(D^4)\le(P-2)\eq(D^4)$. Both the second and fourth moments vanish. By the null rule we can remove $PD$ for every remaining test, completing the descent. A point evaluation at a solution satisfies the same tests.
\end{proof}

\lead{The six patterns} The five rows are independent. For example the columns \(24,45,14,15,25\) form a nonsingular minor. The kernel consists exactly of vectors \(s_{ij}=x_i+x_j\) for five real coordinates \(x_i\), since these satisfy the rows and the displayed map is injective. If all \(s_{ij}\) are signs, then \(x_i-x_j\in\{0,\pm2\}\) by comparing edges through a third vertex. There are at most two values. A repeated value is \(\pm1/2\), so if there are two values one is a singleton.

Up to simultaneous reversal the patterns are \(a_0\), all positive, and \(a_i\) for \(1\le i\le5\), negative precisely on the star at \(i\). In \(a_i\), \(x_i=-3/2\) and all other \(x_j=1/2\). Directly,
\[
 a_0=\sum_{i=1}^5 a_i,\quad
 (v\cdot a_i)_{i=0}^5=(72+d,24-d,24+d,24+d,24+d,-24-d).
\]
The star coordinates form the invertible matrix \(\tfrac12\mathbf1\mathbf1^\top-2I\). Thus any five patterns are independent. Tail totals are odd multiples of 20. No head total cancels one for \(-4<d<4\). At each endpoint a star cancels a tail total of magnitude 20. Reversing if necessary fixes the reference sign and proves the asserted gap.

\section{Reduction without exceeding the degree budget}\label{J:sec4}
An enumeration of sign solutions alone does not justify using their relations under \(\eq\). We show that the reductions above preserve the degree of the required tests.

\begin{lemma}\label{J:filtered}
A head polynomial vanishing on the twelve signed patterns has zero expectation even after multiplication by a tail monomial, whenever the total unreduced degree fits the budget \(2q\).
\end{lemma}
\begin{proof}
Use a linear left inverse of the map \(x\mapsto(x_i+x_j)_{ij}\) to express \(x\) in terms of the spins. The differences \(s_{ij}-x_i-x_j\) lie in the span of the five null rows. Substitution is therefore valid up to the full budget. The spin identities become \((x_i+x_j)^2=1\), with all allowed multipliers.

Write \(\equiv\) for equality modulo these relations and terms of strictly lower degree. For distinct indices,
\[
 x_i x_j\equiv-\frac{x_i^2+x_j^2}{2},\qquad
 x_i^2 x_j\equiv\frac{-2x_i^3+x_j^3}{3},\qquad
 x_i x_j x_k\equiv\frac{x_i^3+x_j^3-x_k^3}{3}.
\]
The second follows by solving the two equations obtained from the first upon multiplying by \(x_i,x_j\). The third follows by multiplying the first by \(x_k\) and using the second. Permuting the third forces all cubes equal in top degree. Hence \(x_i^3x_j\equiv x_j^4\) and \(x_i^2x_j^2\equiv-x_j^4/3\), so the fourth powers agree. Multiplying the quadratic relation by \(x_i^2\) then gives \((1+2-1/3)x_j^4\equiv0\). Reducing any three factors first deals with every quartic monomial and hence every higher degree.

The even space through degree two and the odd space through degree three each have dimension at most six after reduction. Equality is witnessed on the twelve patterns. Set
\[
 J_i=(x_i^2-1/4)/2\quad(1\le i\le5),\qquad
 J_0=1-\sum_{i=1}^5J_i,\qquad A_i=a_{i,e}s_eJ_i
\]
for any fixed edge \(e\). For \(0\le i\le5\), \(J_i\) indicates the pair \(\pm a_i\), and \(A_i\) takes \(+1,-1\) on that pair and zero elsewhere. Linear forms already have dimension five by independence of the stars. Together with constants this accounts for every degree and both parities, since the reductions preserve parity. Evaluation is injective on the reduced spaces. The same reduction works coefficient by coefficient with tail factors.
\end{proof}

\lead{A second reduction with explicit degree accounting} Here is the argument used for the formal proof. Number the vertices $0,\ldots,4$ in this paragraph. Put $X_i=2x_i$, so $X_0=s_{01}+s_{02}-s_{12}$, with $X_1,X_2$ obtained by permutation and $X_j=2s_{0j}-X_0$ for $j=3,4$. Fix a multiplier $W$ of degree at most $t$ and a local head budget $n$ with $n+t\le2q$. The functional $P(f)=\eq(Wf)$ kills $R_i f$ whenever $\deg f+1\le n$, writing $R_i$ here for its row form.

We match the values of $P$ on $1,X_i,X_i^2,X_0^3$ by a signed combination of evaluations on the twelve patterns. Write $E_j(f)$ and $O_j(f)$ for the half-sum and half-difference on a pattern and its reversal, and use a star $*$ to index the all-positive pair. With $C=(7P(X_0)-P(X_0^3))/6$ the required functional is
\[
\begin{split}
 P(1)E_*+C O_* &+\sum_i\frac{P(X_i^2)-P(1)}8(E_i-E_*)\\
               &+\sum_i\frac{C-P(X_i)}4(O_i-O_*).
\end{split}
\]
Indeed $X_i$ is $-3$ on its own star and $1$ on the other positive representatives. An arbitrary extension of $P$ to higher degrees suffices here. Subtract the displayed combination, leaving $L$. It kills the rows with the same budget and vanishes on the listed moments through degree $n$.

Multiplying $L$ by one spin $s$ preserves these conditions with budget $n-1$. To see this, use $2s_{ij}=X_i+X_j$ modulo rows. The relations $(X_i+X_j)^2=4$ give vanishing of the mixed second moments. If $n\ge3$, multiplying these relations by one $X_k$ and solving the resulting linear equations gives equal cube values and $3L(X_i^2X_j)=-L(X_i^3)$ for $i\ne j$. These give the new moments through degree two. If $n\ge4$, apply the same cubic equations to $L'(f)=L(sf)$. For an endpoint $i$ of $s$, they give $L'(X_0^3)=3L'(X_i^2s)=3L(X_i^2)=0$. At each smaller budget use only those identities whose degrees fit. Induction on products of $(1+s)/2$ now gives $L=0$ through degree $n$. In particular the argument permits a multiplier of degree two at order $q+1$ while retaining the full head budget $2q$.

\lead{An independent finite certificate for Lemma~\ref{J:filtered}} Number the ten edges as above, writing $s_1,\ldots,s_{10}$ for the spins in this paragraph. Take the ordered basis candidate
\[
 1,\ s_1,s_2,s_3,s_4,s_5,\ s_1s_2,s_1s_3,s_2s_3,s_1s_4,s_1s_5,\ s_1s_2s_3 .
\]
Its evaluation matrix on the twelve patterns has determinant of absolute value $2^{18}$. For each basis monomial $B$ and spin $s_j$ the ancillary file \texttt{Head16.json} gives a rational identity
\[
 s_j B=\sum_{B'}\lambda_{B'}B'+\sum_{i,T}\mu_{iT}(R_i s)s_T,\qquad
 \deg B',\ 1+|T|\le1+\deg B
\]
for every nonzero coefficient. The parity of each term agrees with $1+\deg B$. All 120 identities are checked after $s_i^2=1$ by comparing coefficients in the full character basis. For example $s_8=-s_1+s_3+s_5+R_1s$ follows from the second row.

Start at $1$ and multiply the letters of an arbitrary monomial in order. At each step use the appropriate identity for every basis term, carrying the row terms forward. A row multiplier increases in degree by at most one per remaining letter. This proves the same filtration bound at every degree. Appending a tail monomial spends only its own degree. Any vanishing polynomial has zero final basis coefficients by the determinant test, and the row terms vanish under the null rule. The argument covers arbitrary lengths even though the largest stored identity has degree four.

Each \(p_i=\eq(J_i)=\eq(J_i^2)\) is nonnegative and the masses sum to one. An even quadratic can prescribe arbitrary values on the six pairs. In contrast, the possible values of a linear form on \(a_0,\ldots,a_5\) constitute exactly the space
\begin{equation}\label{J:space}
 \mathcal Y=\{y\in\mathbb R^6:y_0=y_1+\cdots+y_5\}.
\end{equation}

\section{Tail moments and the one remaining equation}\label{J:sec5}
Write \(k=q-1\), so \(m=2k+1\). Let \(X_e=(1+s_e)/2\) and \(z_j=(1+t_j)/2\), and put \(Z=\sum_jz_j\). Use \(X_S,z_T\) for squarefree products. In these coordinates
\[
 g=G/40= Z-k+c(X),\qquad
 c(X)=\tfrac12(v\cdot s/20-1)=\sum_{|A|\le1}c_A X_A .
\]
Index the twelve oriented patterns by \(u=\pm a_i\), writing \(X(u)=(1+u)/2\), \(b(u)=v\cdot u/20\), \(b_i=b(a_i)\), \(D_i=(m-b_i)/2\). On \(u\), \(g=Z-D(u)\) with \(D(u)=(m-b(u))/2\).

\lead{Step 1. Read the head alone} Extend the functional linearly beyond its budget in any way when necessary. All identities below use only its specified moments. Average over tail permutations. Each such permutation preserves the equation and the root degree, so all three tests survive. Head values stay fixed. Write \(I_{\pm a_i}=(J_i\pm A_i)/2\) for the degree-three indicators from Lemma~\ref{J:filtered}. Then
\[
 \pi_u=\eq(I_u^2)\ge0,\qquad
 \eq(f(X))=\sum_u\pi_u f(X(u))\qquad (\deg f\le m+1).
\]
Indeed the difference of \(f\) and \(\sum_u f(X(u))I_u^2\) vanishes on the patterns and has degree at most \(m+1=2q\). The masses sum to one. This is the only place in the reconstruction that uses nonnegativity.

\lead{Step 2. Determine the mixed moments} Set \(M(S,T)=\eq(X_Sz_T)\) and \(j=|T|\). For \(j<m,\ |S|+j\le m\) and \(a\notin T\), testing \(g\) against \(X_Sz_T\) gives
\begin{equation}\label{J:rec}
 (m-j)M(S,T\cup\{a\})=(k-j)M(S,T)
                  -\sum_{|A|\le1}c_A M(S\cup A,T).
\end{equation}
The \(j\) repeated bits in \(Zz_T\) do not change the product. The other \(m-j\) summands are equal by tail symmetry. Every term on the right has one fewer tail bit than the term on the left and total degree at most \(m+1\). Thus induction beginning at \(T=\varnothing\) determines every allowed moment. At \(j=m-1\), the coefficient on the left is one and \(|S|\le1\). No cubic indicator is multiplied by the full tail.

\lead{Step 3. Realize the determined moments} For a real count \(D\), define \(F_D\) by interpolation of the layer averages at \(0,\ldots,m\) in degree at most \(m\). Equivalently the signed point weight of a set \(B\) of positive tail bits is
\[
 w_D(B)=\frac{\fall{D}{|B|}\fall{m-D}{m-|B|}}{m!}.
\]
At each integer count these weights are uniform on the corresponding layer and zero elsewhere. Each is a polynomial of degree at most \(m\), which proves the formula. For \(j=|T|\) the moment is \(M_j=\fall{D}{j}/\fall{m}{j}\), by counting on the integer layers. It follows that
\[
 F_D((Z-D)z_T)=(m-j)M_{j+1}+(j-D)M_j=0\qquad(j<m).
\]
In particular \(\sum_u\pi_u F_{D(u)}\), evaluating the head at \(X(u)\) on each branch, has the right head values and satisfies~\eqref{J:rec}. Uniqueness proves agreement on every allowed square and equation test. The same argument works with arbitrary real masses when the head representation is given.

\lead{Step 4. Check the last equation separately} The only remaining multiplier is \(z_{[m]}\), since its degree is \(m\). Its branch defect is \((m-D)M_m=-\fall{D}{m+1}/m!\). Using the full spin product and \(G/20=2g\) multiplies that defect by \(2^{m+1}\), since every lower product has zero defect. Pair the factors at indices \(j\) and \(m-j\) to obtain
\[
 -\frac{2^{m+1}}{m!}\fall{D(u)}{m+1}
 =\frac{(-1)^q}{m!}(b(u)^2-1)H_{q-1}(b(u)),\qquad
 H_j(b)=\prod_{a=0}^{j-1}((m-2a)^2-b^2).
\]
Set \(H=H_{q-1}\). This expression is even in \(b\). Pairing opposite masses gives \(p_i=\pi_{a_i}+\pi_{-a_i}\), and the final equation is precisely
\begin{equation}\label{J:defect}
 \sum_{i=0}^5 p_i(b_i^2-1)H(b_i)=0 .
\end{equation}
For necessity one may now average under simultaneous reversal. It sends \(g\) to \(-g\), interchanges opposite branches and preserves all tests. For sufficiency split each \(p_i\) evenly and use the displayed mixture. In both cases each orientation of a pair carries mass \(p_i/2\).

\section{Testing positivity at the last harmonic level}\label{J:sec6}
The signed completion need only be nonnegative on squares of degree-\(q\) roots. There is a degree issue here. A square might have formal tail degree \(2q=m+1\), just beyond the range where interpolation preserves multiplication.

\lead{Remove the top tail term} On coefficient vectors of squarefree degree \(j\), let \(Ue_S=\sum_{a\notin S}e_{S\cup\{a\}}\) and \(D_-=U^\top\) between the appropriate levels. Counting replacements gives \(D_-U-UD_-=(m-2j)I\), so \(U\) is injective below the middle. In particular \(U\) from \(q-1\) to \(q\) is square and onto. The pure tail term of degree \(q\) in any root is the top tail term of \((G/20)f\) for some homogeneous tail form \(f\) of degree \(q-1\) in spins. Subtract it. For a root \(R\) and \(g_s=G/20=2g\), the change \(R^2-(R-g_sf)^2=g_sf(2R-g_sf)\) has multiplier degree at most \(2q-1\). It therefore has zero expectation under the completed functional. This step uses the last equation across branches, since an individual branch may fail that equation.

\lead{An exact identity in bits} Take $k=q-1$, let $B$ be the set of positive tail bits, and write $g=G/40=|B|-k+c(s)$ for an affine head function $c$. If $a$ is the pure tail coefficient array in degree $k+1$, choose $b$ on level $k$ with $Ub=a$. Write $v_b(B)=\sum_{S\subseteq B}b_S$. Then
\[
 v_a(B)=(|B|-k)v_b(B),\qquad
 R-gv_b=R-v_a-c(s)v_b.
\]
A fixed $k$-set in $B$ can be extended in exactly $|B|-k$ ways, proving the first equality. The second root has total degree at most $k+1$ and tail degree at most $k$. The multiplier $v_b(R+(R-gv_b))$ has degree at most $2k+1=m$. The only term at full tail degree is precisely the one controlled by the mixed defect.

\lead{Layer decomposition} Switch to bits \(z_j=(1+t_j)/2\). A harmonic of level \(j\) is a squarefree homogeneous polynomial whose coefficient vector is in \(\ker D_-\). Each coefficient level splits orthogonally as \(\ker D_-\oplus\operatorname{im} U\). Multiplication by \(Z\) on a homogeneous level-\(j\) polynomial yields its raising plus \(j\) times the polynomial. Iteration writes a reduced root as
\[
 \sum_{j=0}^{q-1}\sum_{\nu} h_{j\nu}(z)\,C_{j\nu}(s,Z),
\]
where the \(h_{j\nu}\) have orthonormal harmonic coefficient vectors. Each \(C_{j\nu}\) has total degree at most \(q-j\) and count degree at most \(q-1-j\).

To see both degree bounds simultaneously, fix a head monomial of degree \(a\). Its tail coefficient has degree at most \(\min(q-a,q-1)\). Each raising of a homogeneous level \(l\) multiplies its value by \(Z-l\), using exactly one unit of count degree. Thus a level-\(j\) harmonic has at most \(\min(q-a,q-1)-j\) such factors. At \(j=q-1\) this forces \(a\le1\) and leaves no count factor. The same basis works before the head is specialized.

Under the uniform distribution on an integer layer, different basis harmonics are orthogonal. The squared norm at level \(j\) is \(\fall{Z}{j}\fall{m-Z}{j}/\fall{m}{2j}\). Indeed the average for supports \(S,T\) depends only on \(|S\cap T|\) through \(\fall{Z}{|S\cup T|}/\fall{m}{|S\cup T|}\). Expand this kernel in \(\binom{|S\cap T|}{a}\). Each term pairs sums over supersets of \(a\)-sets, zero by lowering if \(a\) is below either harmonic level. At equal levels only the identity pairing remains. A product of \(j\) disjoint bit differences has coefficient norm squared \(2^j\). Counting layers where all pairs differ gives the stated scalar.

\lead{The remaining test} After the subtraction, each branch root has tail degree at most \(q-1\), so each product has tail degree at most \(2q-2\). The count degree after averaging is at most \(2j+2(q-1-j)=m-1\), so the identity continues to \(D_i\). The factors become
\(H_j(b_i)/(4^j\fall{m}{2j})\). All are positive for \(j\le q-2\) because \(|b_i|<5\). At \(j=q-1\) the coefficient is affine in the head, independent of \(Z\). For this coefficient write its value at \(a_i\) as \(c+y_i\), with \(y\in\mathcal Y\). At the opposite pattern the value is \(c-y_i\) and the count weight is unchanged. The mean of their squares is \(c^2+y_i^2\). The constant square is already covered by the linear test, using \(c\) times any head spin. Conversely, multiply a linear form by \(q-1\) disjoint bit differences. Hence positivity is equivalent to
\begin{equation}\label{J:pos}
 \sum_i p_i H(b_i)y_i^2\ge0\quad\text{for every }y\in\mathcal Y .
\end{equation}

\section{A scalar threshold inside the gap}\label{J:sec7}
\begin{theorem}\label{J:threshold}
For \(-4<d<4\), order \(q\) survives exactly when
\[
 \sum_{i=1}^5\sqrt{b_i^2-1}\ \le\ \sqrt{b_0^2-1}.
\]
Order \(q-1\) always survives in this interval and order \(q+1\) never does.
\end{theorem}
\begin{proof}
The ranges are \(3<b_0<5\) and \(1<|b_i|<3\) for \(i>0\). Only \(H(b_0)\) is negative. Put \(c_i=b_i^2-1\), \(\tau_0=-p_0H(b_0)\), \(\tau_i=p_iH(b_i)\) for \(i>0\). The defect equation~\eqref{J:defect} forces \(\tau_0>0\). Testing~\eqref{J:pos} on a single free star coordinate forces every \(\tau_i>0\). Rescale to \(\tau_0=1\). Then the two constraints become
\[
 \sum_{i=1}^5 c_i\tau_i=c_0,\qquad
 \sum_{i=1}^5 1/\tau_i\le1 .
\]
The second is the sharp Cauchy--Schwarz bound on \((\sum_{i>0}y_i)^2\) in the diagonal norm with weights \(\tau_i\). For necessity, simply test the diagonal inequality on \(y_i=\sqrt{c_i}\) for \(i>0\) and \(y_0=\sum_{i>0}y_i\). This gives \((\sum_{i>0}\sqrt{c_i})^2\le\sum_{i>0}c_i\tau_i=c_0\). For sufficiency use
\(\tau_i=c_0/(\sqrt{c_i}\sum_{j>0}\sqrt{c_j})\).
Divide by \(|H(b_i)|\) including \(i=0\), normalize the masses and use the completion above.

A single star branch supplies order \(q-1\). Every required equation multiplier has degree at most \(2q-3\), and the harmonic factors through level \(q-1\) on that branch are positive.

\lead{An obstruction at order \(q+1\)} Suppose this order survives. For each head monomial \(X_A\), \(|A|\le2\), form \(L_A(f)=\eq(X_A f)\) on the smaller budget \(m+1\). All its equation tests are available because \(m+|A|\le m+2\). Lemma~\ref{J:filtered} gives head masses \(\pi_u X_A(u)\). One can use the unsquared indicators here, since \(\deg(X_A I_u)\le5\), and the original head values already determine these moments. The reconstruction in Section~\ref{J:sec5} only requires the lower tests and the head values. Thus the final defect of \(L_A\) vanishes. By linearity, every head quadratic \(w\) satisfies
\[
 0=\sum_u \pi_u\,w(X(u))\,(b(u)^2-1)H(b(u)).
\]
Take \(w(X)=9-(v\cdot s/20)^2\). Every factor \(b(u)^2-1\) is positive. On a star both \(w\) and \(H\) are positive and on the exceptional pair both are negative. Every summand with positive mass is strictly positive, a contradiction.

\lead{An independent square test} Equivalently, order \(q\) forces \(p_0>0\). Take \(J_0\) times \(q-1\) disjoint bit differences as a root of degree \(q+1\). Its square reduces using \(J_0^2=J_0\) to degree \(2q\) by Lemma~\ref{J:filtered} at the higher order. Its expectation is a positive constant times \(p_0H(b_0)<0\).
\end{proof}

\lead{The transition inside the gap} Multiply the threshold difference by 20 to obtain
\[
 \Phi(d)=4\sqrt{(24+d)^2-400}+\sqrt{(24-d)^2-400}
                  -\sqrt{(72+d)^2-400}.
\]
At zero, \(25\cdot176<4784\). At two, \(4\sqrt{276}+\sqrt{84}>73>\sqrt{5076}\), since \(16^2<276,\ 9^2<84,\ 73^2>5076\). Thus the least even budgets at \(T_0\) and \(T_0-1\) are \(2q+2\) and \(2q\).

\begin{corollary}\label{J:exactcut}
Write \(d_*=\sqrt{688-32\sqrt6}-24\) and \(T_*=T_0-d_*/2\).
Throughout the gap of the construction,
\[
 E(T)=
 \begin{cases}
    2q   & T_0-2<T<T_*,\\
    2q+2 & T_*\le T<T_0+2 .
 \end{cases}
\]
For \(D(T)\) the first line holds if \(n\ge4q-3\), and the second holds if \(n\ge4q+1\). These are sufficient length conditions. For the fourteen-item list the transition is at \(T_*\simeq228233.654795\).
\end{corollary}
\begin{proof}
Write \(\Phi=4\sqrt A+\sqrt B-\sqrt C\) in the order above. Let
\(U=112-d^2-48d\), \(V=32\sqrt6\), \(R=C-16A-B=16(U+12d)\) and \(S=8\sqrt{AB}\). The first square gives \(\Phi\le0\) exactly when \(R\ge S\). Expansion gives
\[
   R^2-S^2=192(U^2-V^2).
\]
If \(R\ge S\), then \(R\ge0\), so \(U\ge-12d>-48>-V\). Consequently \(U^2\ge V^2\) forces \(U\ge V\). Conversely \(U\ge V\) implies \(R>0\) and \(R^2\ge S^2\), hence \(R\ge S\). The sign condition excludes the other root of the squared equation. Now \(U\ge V\) means \((24+d)^2\le688-V\), or exactly \(d\le d_*\), with \(0.690409<d_*<0.690410\). The bound follows by squaring the positive quantities at the two rational endpoints.
The direction reverses under \(T=T_0-d/2\). Theorem~\ref{J:threshold} gives the two even budgets. The extension and odd-budget arguments in the next section give the assertions for longer lists and ordinary degree.
\end{proof}

\lead{Finite check} At \(228234\), exact elimination on all fifteen spins gives positive indices \(31,55\) for the even and odd moment blocks of sizes \(106,470\), with all other eigenvalues zero. The signed weights satisfy all \(4944\) equation tests through multiplier degree five. These are checks of the example.

\section{Longer lists and ordinary degree}\label{J:sec8}
\lead{A fixed center for every length} For the family of Theorem~\ref{J:jump}, the base list has $2q+8$ entries and
\[
 T_0=99984+25650(2q-1).
\]
Adjoin any number of positive integer entries $a\ge T_0+2$, allowing repetitions and equality. Neither endpoint moves. Selecting even one new item gives a sum at least $T_0+2$, while selecting none retains both old witnesses. Throughout the open gap this extension preserves refutability at every even budget $2k$, $k\ge2$.

To see this for one new Boolean variable $x$, write $g=\sum_i w_i x_i-T$ for the old equation. Any refutation of $g+ax$ restricts at $x=0$ to one of $g$. Conversely suppose $L$ survives order $k$ for the extended equation. Testing against $x$ gives
\[
 0=(a-T)L(x)+\sum_i w_i L(xx_i).
\]
Here $a-T>0$. Both $x$ and $xx_i$ square to themselves and have degree at most two. Thus $L(x)=0$. The null-polynomial argument gives $L(xp)=0$ for $\deg p\le2k-1$. Explicitly, for every monomial $u$ of degree at most $k-1$, the row of $x$ first gives $L(xu)=0$. As $(xu)^2=xu$, the row of $xu$ now vanishes against every monomial of degree at most $k$. Splitting $p$ proves the claim by linearity. The old coordinates therefore carry a surviving functional. Induction proves the assertion for any number of new items. The needed orders start at $q-1\ge2$.

\lead{Why retain the copy construction} The fixed-center extension proves the degree statement. The grouping and perturbation arguments below use a different extension with controlled scales and tied spins.

\lead{Adding coordinates} To append one raw item, introduce a spin \(u\) and add \(P(u-s_{12})\) to \(G\) with \(P\) an even integer exceeding the sum of the previous absolute coefficients uniformly over \(|d|\le4\). Repeat with fresh spins. This leaves \(v_{15}\) fixed and all other coefficients even, nonzero and independent of \(d\). Recompute \(W,T_0\) from the enlarged list. On actual solutions every new spin equals \(s_{12}\). The endpoint solutions extend and the gap persists.

For the moment argument \(D'=u-s_{12}\) satisfies \((D')^4=4(D')^2\). The proof of Section~\ref{J:patterns} now works at order two, sufficient even for \(q-1\). After imposing all these null differences, a functional restricts to one for the original equation. Conversely substitution \(u=s_{12}\) lifts a functional at no degree cost. Thus all three order conclusions persist.

\lead{A Boolean form of the copy step} For a weight $a>0$ replace $a$ by $s,s+a$ and shift the target by $s$. With bits $x,y$ the new affine equation is $sD+g$, where $D=x+y-1$ and $g$ is the old equation using $y$ for $a$. Choose the copy scale sufficiently large that $s>W+|T_0|+2$ with the old center and total. For a positive original spin coefficient one has $s=P-a$, and for a negative one $s=P$, up to ordering the two bits. This is a sufficient choice of scale.

The assignments with $x+y=1$ have the old residual. The other two choices have residual of magnitude greater than two at the new center. At order $k\ge2$, use $D^4=D^2$ and, for each Boolean bit $z$ or the constant one,
\[
  (D^2\pm Dz)^2+(D-Dz)^2=D^4+D^2\pm2zD^3 .
\]
Positivity gives $|L(zD^3)|\le L(D^2)$. Hence $|L(gD^3)|\le(W+|T|)L(D^2)$. Testing $sD+g$ against $D^3$ forces $L(D^2)=0$. The null-polynomial rule removes $D$ from all equation tests. The reverse restriction substitutes $x=1-y$ at no degree cost.

\lead{Odd budgets} Suppose a functional on the raw \(n\) spins survives order \(k\). Extending it through degree \(2k+1\) requires solving the equation tests against characters of size \(2k\). The new moments of size \(2k+1\) enter through the transpose of the weighted raising map
\[
 e_S\longmapsto\sum_{i\notin S}w_i e_{S\cup\{i\}} .
\]
Changing basis by products of the corresponding nonzero coefficients conjugates the unweighted map to this one. It is injective when \(n>4k\), by the commutator in Section~\ref{J:sec6}. Its transpose is therefore onto and the new moments exist. Positivity tests at the odd budget are unchanged. Apply this at \(k=q-1,q\). More explicitly, if the least even budget is $2s$, the only possibilities are $2s-1$ and $2s$. Excluding $2s-1$ requires the argument only at $k=s-1$, so the sufficient condition is $n\ge4(s-1)+1$. At $T_*$ use $s=q+1$. This proves the ordinary-degree claims, including the three values in the table since \(14>12\).

\subsection{A limitation of signed groupings}
Partition the augmented spins into blocks, assign a sign to each member and use the absolute signed totals as lengths, dropping zeros. Consider the test requiring the largest \(q\) lengths to sum to strictly less than half the total. It cannot pass anywhere in this gap.

Indeed take the highest coefficient scale \(P\) not cancelling in every block. The corresponding integer vector \(v'\) across blocks has support at most four. The function \(J(v')\) given by twice the sum of its \(q\) largest magnitudes minus the total magnitude is at least one for such a nonzero vector since \(q\ge3\). It is 1-Lipschitz in the \(\ell_1\) norm, as a maximum over choices of \(q\) positions. The lower scales together cost less than \(P\). Thus \(J>0\). Copied spins must in particular be tied to the original with matching sign.

If all scales cancel and \(l\) blocks touch the original head, independent sign flips produce \(2^{l-1}\) different patterns up to reversal in dimension at most \(l\). For \(l\ge4\) there are too many patterns, and for \(l=3\) any four are independent. Hence \(l\le2\). Passing requires at least \(2q+1\) lengths, leaving two pure head blocks and all \(2q-1\) tail spins separate. Their head lengths \(A,C\) must obey \(|A-C|<20\), by comparing the larger and \(q-1\) tails with the rest. Yet a difference of the two blocks realizes a head magnitude greater than 20. This contradiction concerns just the stated comparison test.

\section{Persistence under perturbations}\label{J:sec9}\label{J:perturb}
We finish Theorem~\ref{J:jump}. A continuity argument on the full moment matrix would be insufficient because it has a kernel. We give a fixed smaller space on which the forms are positive definite at the relevant points.

\lead{Continue the signed weights} Keep the oriented head patterns including copies. At \(d=0\), take the strictly feasible masses from Theorem~\ref{J:threshold}. On branch \(i\) let \(\mu_i(t)\) be the weights of \(p_iF_i\). As \(g_i\mu_i\) is orthogonal to every character except the top one, for constants \(\kappa_i\) we have
\[
 \mu_i(t)=\frac{\kappa_i\prod_{j=1}^m t_j}{2^m g_i(t)},\qquad
 \sum_i\kappa_i=0 .
\]
The sum constraint is exactly the last equation test. Under small changes to the weights and target, each branch equation becomes \(g'_i=b'_i+\sum_j w'_jt_j\) with \(w'_j\) near 1. Keep the \(\kappa_i\), replace the denominators and divide all masses by their common positive total. No denominator vanishes in a sufficiently small neighborhood. Average with the reversals as before. The equation tests still hold, including the cancellation for the top tail character. We only need a witness supported on these head patterns, so we need no new row recovery after perturbation.

\lead{Fix the space of reduced roots} First remove pure tail degree \(q\) by the perturbed global equation using weighted raising. On each branch reduce degrees \(q-1,\ldots,1\) in turn by subtracting multiples of \(g'_i\) with multiplier degree at most \(q-2\). Changing the square this way preserves its branch value since \((q-2)+(q-1)=m-2\). At each level retain the fixed harmonic complement \(\ker D_-\) in spin coordinates. For \(\sum_j|w'_j-1|\le 1/2\) the decomposition into this complement and the weighted raising image follows from the right inverse of \(D_- U_{w'}\) on the preceding level. Indeed below the middle, the commutator gives \(\|Ux\|_2\ge\|x\|_2\). Each single-coordinate raising map has norm at most one. Thus
\[
 \langle x,D_-U_{w'}x\rangle=\langle Ux,U_{w'}x\rangle
 \ge \|Ux\|_2^2-\tfrac12\|Ux\|_2\|x\|_2
 \ge \tfrac12\|Ux\|_2^2 .
\]
The square operator is injective, hence invertible. Given \(z\), solve \(D_-U_{w'}x=D_-z\) and retain \(z-U_{w'}x\). This bound concerns the projection only. Positivity is addressed separately below.

At level \(q-1\) the projection is common to all branches, since its raising part depends only on the tail weights. By reversal parity the vectors of top coefficients still belong to \(\mathcal Y\) or the constant line, as in Section~\ref{J:sec6}. At lower levels allow independent coefficients on all patterns, enlarging the test space. Spin harmonics of level \(j\) are \(2^j\) times the corresponding bit harmonics, since all lower terms vanish by lowering.

\lead{Strict positivity} On this fixed enlarged space all lower blocks are positive definite at the original point, as every \(p_i>0\). At the top the rescaled coefficients satisfy \(\tau_i=299/55\) for \(i>0\), so \(\sum_{i>0}1/\tau_i=275/299<1\). Positivity is strict on \(\mathcal Y\) and also on constants since \(\sum_{i>0}\tau_i>1\). The two parity parts are tested separately because their cross term is odd under reversal. Positive definiteness persists by continuity in finite dimensions. This proves survival at order \(q\) near the middle target.

\lead{The other target} At \(d=2\) use a single star. Continue its signed weights by the same formula, normalizing that branch alone. The order-\((q-1)\) tests do not reach the top character. The harmonic factors through \(q-1\) on this branch are strictly positive, so the same reduction preserves survival.

\lead{The upper bounds} At fixed order the set admitting a surviving functional is closed in the input coefficients. Indeed every tested character is a product of two characters of root degree, hence its moment has magnitude at most one. The finite moment vectors lie in a compact box, and limits preserve positivity and the equation constraints. Thus the two refutations persist on neighborhoods as well. The closed segment between the original targets has positive distance from every subset sum. It stays inside a single gap under small perturbations. Avoid the finitely many proper hyperplanes defining equal sums for two different subsets. Rational choices are dense in the remaining open set. Common scaling proves the integral assertion and completes Theorem~\ref{J:jump}.\hfill\(\square\)

\section{Relation to earlier work and formal evidence}\label{J:sec10}
Grigoriev~\cite{G} and Lee et al.~\cite{LP} give the uniform-weight benchmark. The use of layer averages and harmonic components is related to the slice theory of Filmus~\cite{Filmus}, the decomposition in~\cite{LP} and the symmetry approach of Potechin~\cite{Pot}. The calculation here couples the branches through one defect equation and a five-dimensional space of linear values. A quadratic can separate the exceptional pattern, explaining why the next order cannot survive.

In a complete cardinality gap, all subsets of some size fall below the target and all sets of the next size exceed it. Part~I gives a constant degree on each such gap. Here subsets of the same size can occur on opposite sides. No theorem of Part~I is used in the proof above.

\lead{Earlier formal results} The archived Lean 4.19.0 statement \texttt{Scope18.paper16} proves equality of comparisons at $228233,228234$, exact ordinary degrees six and eight, and a fixed-order extension by copies of $228237$ for every $n\ge14$. Section~\ref{J:sec8} gives both a fixed-center version and a shifted copy construction. Earlier supplements establish the slice calculations, top raising map, signed tail completion, harmonic pairing, scalar inequalities and the three-order theorem under abstract head assumptions. The finite table has a separate conditional proof in \texttt{RoundNine.Head.factor\_of\_table}.

\lead{Concrete family in Lean} The proof starts from the five actual rows. In the namespace \texttt{Ten}, the results \texttt{descend} and \texttt{filtered} identify the surviving patterns. The results \texttt{separate}, \texttt{coordinates} and \texttt{linear\_forms} provide the interpolation data. These steps discharge the assumptions of \texttt{RoundNine.Transition.result}. A separate table checks the twelve evaluations over the rationals.

In \texttt{Ten.alternative} the two directions of the certificate criterion use the real Boolean function space. For the separation direction, split a bit monomial of degree at most $2q$ as $ab$ with both degrees at most $q$. Since $a^2=a$ and $b^2=b$, the sum of $(1-a)^2,(1-b)^2,(a\pm b)^2$ is $2(1\pm ab)$. This gives a constant bound in the cone for each monomial and hence for their span. The M.~Riesz extension theorem then extends a positive functional on constants. The equation multiples have both signs in the cone.

\texttt{Ten.reference} proves the equivalence under reference fixing and sign changes. The list has nine positive head entries and $m$ tail entries. The stored zero at edge $15$ is a dummy coordinate. The definition \texttt{Ten.certificate} requires every root and the multiplier to ignore it. \texttt{Ten.literal} identifies the equation with twice the raw affine equation, with $T_0=99984+25650m$. Scaling the multiplier absorbs the factor two. The theorems \texttt{Ten.gap}, \texttt{Ten.minimum} and \texttt{Ten.adjacent} prove the endpoints, the exact least even budgets and their values at the three neighboring targets. The parameter is $k=q-1$, so the formal family has $m=2k+1$ and $n=m+9=2q+8$. 
\lead{Ordinary degrees and all lengths in Lean} The theorem \texttt{Eleven.iff\_even} moves certificates between the stored labels and an ordinary list, including the multiplier bound. The theorem \texttt{Eleven.family} now gives the gap and the piecewise budget rule for every permitted length. It uses \texttt{Eleven.pad\_info} and the independently proved \texttt{ProofAudit.odd\_iff}, which removes the highest multiplier layer by induction. The theorem \texttt{Eleven.adjacent} specializes to the three neighboring targets. The separate Boolean copy step is in \texttt{Eleven.shifted} and \texttt{Eleven.shift\_transition}. The grouping obstruction and the general perturbation argument remain written proofs.

\clearpage
\part{The Order of the Digits: One Contradiction, Two Encodings}\label{part:pack}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\textbf{Part III in brief.} A graph cannot contain a clique of size \(k\) and admit a coloring with \(k-1\) colors. We express this contradiction by Boolean equations and pack them into a single equality with positive integer coefficients. In the original order the minimum static real sum-of-squares degree is \(2k+4\). Moving just the clique count to the lowest place gives a refutation of degree at most eight. Both encodings still require superpolynomially many nodes in an integer branching proof on an explicit family. The key point is that low-degree moments can recover a high digit at a cost controlled by its target value, while the lowest digit follows from the remaining equation.}}
\bigskip

\section{What changes when a row moves?}\label{P:sec1}
An exact Boolean assignment can read a packed equality one digit at a time. A bounded-degree algebraic proof has a different constraint. It can test the equation only against low-degree polynomials. We ask whether moving a single digit changes the degree required to prove the same contradiction.

\begin{theorem}\label{P:main}
Let \(k\ge10\) and \(r\ge 2k+3\). The two packings in Section~\ref{P:family} use the same Boolean variables, rows and radices. They differ in the position of one count row. The first order has degree \(2k+4\). The other has degree at most eight. The branching proof uses the real relaxation in the closed box \([0,1]\) in every coordinate. The tree bounds hold for the infinite family in Section~\ref{P:trees}, with \(L\) the binary listing length of the packed equation as measured in Section~\ref{P:sec7}. For the decoded system we use the same size parameter.
\end{theorem}

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Available equations & Static degree & Branching tree size\\
\midrule
Color counts first & \(2k+4\) exactly & \(\ge B(L)\)\\
Clique count first & \(\le 8\) & \(\ge B(L)\)\\
All rows supplied separately & \(\le 8\) & \(\ge B(L)\)\\
\bottomrule
\end{tabular}\\[4pt]
\(\displaystyle B(L)=2^{c L^{1/16}/(\logg L)^{5/4}}\) for an absolute \(c>0\).
\end{center}

\lead{What the comparison holds fixed} Moving the count changes the integer coefficients and target. It preserves the underlying equations, their variables and their Boolean meaning. The upper bound of eight need not be optimal. Each tree bound counts nodes in the specified proof system. A reader who recognizes the graph contradiction can establish infeasibility immediately.

\lead{Proof outline} A Boolean restriction exposes a classical fractional counting equation in the first order. For the upper bounds we recover the rows from high to low. The branching argument uses containment of real relaxations, a stronger requirement than equivalence on Boolean assignments.

\section{The two integer equalities}\label{P:sec2}\label{P:family}
Write \(t=k-1\). There are \(r\) vertices and \(t\) colors. The variable \(X_{ic}\) says that vertex \(i\) receives color \(c\), and \(Y_i\) selects a vertex for the clique. For each unordered pair \(e=\{i,j\}\), two bits \(V_e,U_e\) indicate an edge required by the clique and an edge respected by the coloring. Link them by \(V_e\le U_e\). All slack variables below are distinct Boolean variables.

\begin{align*}
 C_i&=\sum_{c=1}^t X_{ic}-1, & K&=\sum_{i=1}^rY_i-k,\\
 A_e&=Y_i+Y_j-V_e+a_{e1}+a_{e2}-1, &
 H_e&=V_e+h_e-U_e,\\
 B_{ec}&=X_{ic}+X_{jc}+U_e+\sum_{\ell=1}^3 b_{ec\ell}-2. &&
\end{align*}
Each residual is required to vanish. If two selected vertices share a color, \(A_e=0\) forces \(V_e=1\), and \(H_e=0\) forces \(U_e=1\). The corresponding color row \(B_{ec}\) then exceeds zero. The \(k\) selected vertices would therefore need \(k\) different colors.

\lead{Packing} Give each count row radix \(r+2\) and every other row radix \(8\). For an ordered sequence of residuals \(g_1,\ldots,g_m\) with radices \(R_j\), set
\[
 p_1=1,\qquad p_{j+1}=R_jp_j,\qquad G=\sum_{j=1}^m p_jg_j.
\]
We use \(G=0\) as the single input equation. The two orders, read from low to high, are
\[
   (C_1,\ldots,C_r,K,A,H,B)
   \qquad\text{and}\qquad
   (K,C_1,\ldots,C_r,A,H,B).
\]
Here \(A,H,B\) denote the corresponding lists in fixed internal orders. Every residual is integral on bits and satisfies \(|g_j|\le R_j-1\) on the cube. Reduction modulo \(R_1\) forces \(g_1=0\) on a Boolean solution. Division by \(R_1\) and repetition force every remaining row. The converse follows by summation. The only negative variable coefficients are those of \(V_e\) in \(A_e\) and \(U_e\) in \(H_e\). In each case a later positive occurrence at a higher place dominates. Thus every weight is positive.

\lead{Relation to known results} Filmus, Hrube\v{s} and Lauria~\cite{FHL} used equation packing in their work on syntactic Cutting Planes. Grigoriev~\cite{G} and Lee, Prakash, de Wolf and Yuen~\cite{LP} studied the fractional unit-weight equation. Pudl\'ak's circuit lower bound~\cite{P} and the interpolation theorem of Gl\"aser and Pfetsch~\cite{GP} provide the branching ingredients. Our comparison varies one place in a fixed row system and measures how the two proof systems respond. The distinction between a row available as an axiom and a row encoded in a coefficient is essential.

For example, \(k=10\) and \(r=23\) give degree exactly 24 and at most eight on the same underlying rows. Already at this size an order-four functional can recover a count of ten if that count is last to be recovered. The tree lower bound is asymptotic and makes no numerical prediction at this size.

Goel~\cite{Goel} studies separations between hierarchies on binary polytopes. The comparison here measures total degree for one equation under two specific encodings and tree size in the same branching model for both.

\section{Why the original order requires large degree}\label{P:sec3}
All polynomials are real. We reduce modulo \(Z^2-Z=0\) for every Boolean variable \(Z\). A static degree-\(d\) refutation of \(G=0\) is an identity on the cube
\[
  -1=\sum_i f_i^2+uG,\qquad
  \deg f_i\le\lfloor d/2\rfloor,\qquad\deg u\le d-1 .
\]
For separate affine rows we allow one multiplier per row. Multilinear reduction can be expressed using Boolean axioms without increasing the degree.

\lead{The lower bound} Keep the variables \(Y_i\) free. Set every color bit to zero, put \(U_e=V_e=1\) and \(h_e=0\), choose the three color slacks as \((1,0,0)\), and choose the two clique slacks as \((1-Y_i,1-Y_j)\). This substitution preserves Booleanity and does not increase degree. All pair and link rows vanish identically. Every vertex count has residual \(-1\).

Put \(Y=\sum_iY_i\) and \(P=(r+2)^r\). In the original order the restricted equation is
\[
 P(Y-k)-\sum_{j=0}^{r-1}(r+2)^j=P(Y-\alpha),\qquad
 \alpha=k+\frac{1-P^{-1}}{r+1}.
\]
In particular \(k<\alpha<k+1\). Grigoriev's fractional knapsack lower bound~\cite{G} excludes degree at most \(\min\{r,2k+3\}\) here. The hypotheses hold because \(k<\alpha<r-k\) and \(r\ge2k+3\). Any lower-degree proof of the original equality would restrict to a proof of this forbidden degree, after rescaling its multiplier. This proves the lower bound \(2k+4\). One can also check this lower bound by the complete-gap formula of Part~I (Theorem~\ref{G:gap}). The restricted unit list has its gap after layer \(k\), so its degree is \(\min(r+1,2k+4)=2k+4\), including \(r=2k+3\). The restriction alone gives no upper bound on the original equation.

\lead{The dual description used below} At even budget \(2q\), a pseudoexpectation is a linear functional \(\E\) through degree \(2q\) with
\[
 \E[1]=1,\qquad \E[f^2]\ge0\quad(\deg f\le q),\qquad
 \E[Gu]=0\quad(\deg u\le 2q-1).
\]
We recall why excluding all such functionals suffices. In the space of multilinear polynomials through degree \(2q\), let \(C\) be the cone of sums of squares of degree-\(q\) or lower polynomials and let \(J\) be the subspace of allowed equation multiples. The constant \(1\) is interior to \(C\). Indeed, use as a basis all products of at most \(q\) distinct signs \(1-2Z\). The Gram map is onto by splitting each sign monomial of degree at most \(2q\) into two factors. A positive multiple of the identity maps to 1. Thus a positive definite matrix maps to 1 under a surjective linear map.

If \(-1\notin C+J\), separate \(-1\) from the open convex cone \(\operatorname{int}(C)+J\). The nonzero separating functional is nonnegative on \(C\) by continuity, vanishes on \(J\), and is strictly positive at the interior point \(1\). Normalization gives the desired pseudoexpectation. Conversely such a functional rules out a refutation by evaluation.

\section{Recovering the high digits}\label{P:sec4}
Fix a pseudoexpectation of order \(q\) for the packed equality. Call a row \(g\) recovered when \(\E[g f]=0\) for every \(f\) of degree at most \(q\). The equality \(\E[g^2]=0\) is sufficient by Cauchy--Schwarz on the degree-\(q\) moment form.

\begin{lemma}\label{P:row}
Let \(q\ge1\). Suppose the higher rows have been recovered. The current row is \(g=\sum_{\ell=1}^m z_\ell-b\), where the \(z_\ell\) are literals on distinct variables and \(0\le b\le m\) is integral. If \(q\ge b+2\), the row can be recovered. The lowest row can always be recovered once every higher row has been recovered.
\end{lemma}

\begin{proof}
Write \(p\) for the current place and \(V\) for the contribution of all lower rows. A test \(I\) of degree at most \(q\) satisfies
\[
 p\,\E[Ig]=-\E[IV].
\]
If \(0\le\E[IZ]\le\E[I]\) for every bit \(Z\) and \(\E[I]\ge0\), the affine bounds on the cube give
\[
 |\E[IV]|\le \sum_{\ell<j} p_\ell(R_\ell-1)\E[I]=(p-1)\E[I].
\]
For positive mass, evaluate the affine form at coordinates \(\E[IZ]/\E[I]\). For zero mass every term vanishes. Thus any test on which the magnitude of the row expectation is at least the mass must have zero mass.

For a set \(U\) of \(b+1\) counted literals use the product \(z_U=\prod_{\ell\in U}z_\ell\). It and its products with another bit or its complement are Boolean events of degree at most \(b+2\). Each equals its square on the cube, so its expectation is nonnegative. Since \(\E[z_U g]\ge\E[z_U]\), the product has mass zero. Cauchy--Schwarz now forces all its pairings to vanish through degree \(q\).

For each \(|S|\le b\) use the polynomial
\[
 J_S=\sum_{U\supseteq S,\ |U|\le b}(-1)^{|U|-|S|}z_U .
\]
On inputs with at most \(b\) counted literals true, it indicates the exact support \(S\). Thus \(J_S^2-J_S\) and \(J_Sg-(|S|-b)J_S\) vanish there. In the \(z\)-coordinates all coefficients of degree at most \(b\) vanish by triangular inversion on subsets. Each surviving monomial contains at least \(b+1\) counted literals. Their expectations vanish by the preceding paragraph, also after multiplying the first error by any bit or its complement. The largest resulting degree is \(2b+1\), leaving at most \(b\) factors after removing \(b+1\).

It follows that \(J_S,J_SZ,J_S(1-Z)\) have the same expectations as their squares. The place bound forces \(\E[J_S]=0\) for \(|S|<b\). Finally \(g^2-\sum_{|S|\le b}(|S|-b)^2J_S\) vanishes on the same supports and has degree at most \(\max\{2,b\}\). Hence \(\E[g^2]=0\). For the lowest row use the packed equation directly, since \(V=0\).
\end{proof}

\section{The upper bounds}\label{P:sec5}
The count lemma applies to every row. In \(A_e\) replace \(-V_e\) by \((1-V_e)-1\), giving a sum of literals with target two. In \(H_e\) the same rewrite of \(-U_e\) gives target one. Each \(B_{ec}\) has target two. The vertex counts have target one. The only large target is \(k\) in the clique count.

\subsection{A first argument}
In the original order take \(q=\max\{12,k+2\}\). In the moved order take \(q=12\). Descending from the highest row, Lemma~\ref{P:row} recovers every row in either case. In the second order the count with target \(k\) lies at the lowest place, where no test of \(k+1\) literals is necessary.

For two vertices \(i,j\) and one color \(c\), let
\[
   D=X_{ic}X_{jc}Y_iY_j,\qquad S_c=\sum_i X_{ic}Y_i .
\]
The three local rows \(A_e,H_e,B_{ec}\) involve just twelve bits. Expand \(D\) as the sum of full local assignment indicators with \(D=1\). For each such assignment \(\alpha\), some row \(g\) is violated. Its indicator \(I_\alpha\) satisfies \(I_\alpha=I_\alpha g/g(\alpha)\) on the cube. Since \(\deg I_\alpha\le12\), row recovery gives \(\E[D]=0\). For the decoded system this identity has degree at most 13.

The cross terms in \(S_c^2\) consequently have zero expectation. The diagonal terms are Boolean, so \(\E[S_c^2]=\E[S_c]\). Positivity gives
\[
 0\le \E[(1-S_c)^2]=1-\E[S_c].
\]
Yet multiplying each color count by \(Y_i\) and summing yields \(\sum_c\E[S_c]=k\), contradicting \(t=k-1\). By duality the original degree is at most \(2k+4\) for \(k\ge10\), which matches the lower bound. The initial proof gives degree at most 24 for the moved equation. On the decoded rows the identity \(\sum_c(1-S_c)^2=-1\) modulo the rows and Boolean axioms gives degree at most 13.

\subsection{The sharper argument}
For the moved equation, order four already recovers every row. Consider just the three Boolean events
\[
  Y_iY_j(1-V_e), \qquad V_e(1-U_e),\qquad X_{ic}X_{jc}U_e .
\]
On each event the corresponding residual \(A_e,H_e,B_{ec}\), respectively, is at least one. Multiplying the row by the event gives the event plus products with slack bits. Each product has degree at most four and nonnegative expectation. The recovered row therefore forces zero event mass.

Multiply \(D\) by \(1=(1-V_e)+V_e(1-U_e)+V_eU_e\). For the first event the remaining factor is \(X_{ic}X_{jc}\), for the second it is \(D\), and for the third it is \(V_eY_iY_j\). All have degree at most four. Cauchy--Schwarz gives \(\E[D]=0\) again. The same color argument proves the upper bound of eight for both the moved and decoded systems.

\section{Why the branching lower bound survives}\label{P:sec6}\label{P:trees}
A Stabbing Planes tree branches on \(a^\top x\le b\) versus \(a^\top x\ge b+1\) with integral \(a,b\). Each leaf must have empty real relaxation. We count nodes. All real variables throughout this section lie in the \emph{closed} interval \([0,1]\).

\lead{Why both endpoints matter} For the coordinate split \(x_i\le0\) versus \(x_i\ge1\), the box gives the two faces \(x_i=0\) and \(x_i=1\). If the upper endpoint were removed, the second face would vanish before any graph constraint was imposed. Repeating the split would leave only the all-zero point, which violates a positive count. That short tree explains why the endpoint convention is part of the theorem.

\lead{A source with private equations} Introduce a shared graph \(Z\). Keep the color and clique rows and their separate pair rows, with their respective slack bits. Replace the link rows by \(V\le Z\le U\) coordinatewise. For fixed Boolean \(Z\), a private coloring completion exists exactly when \(Z\) is \(t\)-colorable. One direction restricts a coloring of \(U\) to \(Z\). For the other set \(U=Z\) and fill the slacks. Likewise a private clique completion exists exactly when \(Z\) contains a \(k\)-clique, by taking \(V=Z\) in the reverse direction. The clique slack total is \(1-Y_i-Y_j+V_e\), and the color slack total is \(2-X_{ic}-X_{jc}-U_e\). The respective graph conditions put both totals in \(\{0,1,2\}\), which the displayed slack bits realize.

\lead{Interpolation applies to this source} The two sides share only \(Z\). Their shared coefficients are nonnegative in \(Z-U\le0\) and nonpositive in \(V-Z\le0\), respectively. Split each private equality into two inequalities. The sign hypothesis of Gl\"aser--Pfetsch~\cite[Theorem 4]{GP} holds even with the slack bits present. For a source tree of \(s\) nodes on \(v=r^{O(1)}\) variables, their result gives a monotone real separator with \(g\) gates satisfying
\[
 \logg g=O\big(\logg v\,(\logg v+\logg(s+1))\big).
\]
Here $v$ counts all private and shared variables. The bound concerns monotone real circuits. Replacing it by a statement about Boolean gates alone would leave a gap. The affine map used below preserves both endpoints of every slack interval because $0\le V_e\le Z_e\le U_e\le1$ implies $0\le U_e-V_e\le1$, including equality.

\lead{Matching the rounding conventions} For powers of two \(r\) sufficiently large set \(\theta(r)=(r/\logg r)^{2/3}/8\) and \(k=\lceil\theta(r)\rceil\).
The lower bound of Pudl\'ak~\cite{P}, as stated in~\cite[Theorem 2]{GP}, uses a floor. Start with \(r/2\) vertices and \(k_0=\lfloor\theta(r/2)\rfloor\). Add a clique of size \(k-k_0\) adjacent to all old vertices and fill the remaining positions with isolates. The new clique extends any old \(k_0\)-clique to size \(k\), and a \((k_0-1)\)-coloring extends using \(k-k_0\) additional colors. Restricting a separator for the larger graphs therefore separates the smaller promise by fixing input wires to constants. There is room for the added vertices because \(k=o(r)\). The circuit bound and interpolation imply
\[
  \logg g=\Omega((r/\logg r)^{1/3}),\qquad
  \logg(s+1)=\Omega\big(r^{1/3}/(\logg r)^{4/3}\big).
\]

\lead{Transfer to both orders} Forget \(Z\) and put \(h_e=U_e-V_e\). This integer-affine map sends every real source point into the decoded system and hence into each packed relaxation. Substitute the map into each query of a target tree. The queries remain integral and any real point reaching a source leaf would map to a point of the corresponding empty target leaf. This gives a source proof of no greater size. Merely preserving infeasibility on Boolean assignments would not justify this argument.

\section{Measuring the instance and reading the result}\label{P:sec7}
Put \(E=\binom r2\) and \(M=Et\). There are \(N=rt+r+5E+3M\) bits, \(r+1\) count rows and \(2E+M\) radix-eight rows. The largest place is
\[
 p_{\max}=(r+2)^{r+1}\,8^{2E+M-1}.
\]
A private slack at that place has weight \(p_{\max}\), and no weight reaches \(2p_{\max}\) since each signed row coefficient has magnitude at most one. Consequently \(N\sim3M\) and \(\logg\max_i w_i\sim3M\) along the stated family. This is a size calculation for these deliberately structured equations.

Use a binary listing whose cost per positive integer is twice its bit length plus one, including the target. Each of \(N\) weights has \(O(M)\) bits and the target needs at most \(O(M+\log N)\) bits. At least half the \(M\) color-pair rows have private slack weights of bit length \(\Omega(M)\). Thus
\[
 L=\Theta(M^2)=\Theta\!\left(\frac{r^{16/3}}{(\logg r)^{4/3}}\right).
\]
It follows that \(\logg L=\Theta(\logg r)\) and
\(L^{1/16}/(\logg L)^{5/4}=\Theta(r^{1/3}/(\logg r)^{4/3})\).
This proves the tree bound in Theorem~\ref{P:main}.

\lead{What the example establishes} One can change the static algebraic degree while preserving the row system and a common lower bound for integer branching. The two tree sizes need not be equal. These are claims about specified proof systems on an explicit family. They do not give a complexity lower bound for general algorithms.

\section{Finite checks and what Lean proves about Part III}\label{P:sec8}
The local computation can be checked independently on the \(2^{12}\) assignments. Exactly 256 make \(D=1\), and each violates at least one of the three rows. The two substitutions for the clique slacks in Section~\ref{P:sec3} hold for all four choices of \(Y_i,Y_j\). These checks only concern the local identities.

The archived Lean 4.19.0 declaration \texttt{PackProof.order\_gap} proves the algebraic comparison. The joint asymptotic statement \texttt{Part19.corrected\_claim} proves the branching and degree bounds along a common family. It proves the needed special cases internally. Section~\ref{P:trees} instead invokes the published interpolation and circuit theorems. These two routes to the conclusion should be assessed separately. The supplementary lemma \texttt{fractional\_count} in \texttt{FiveLimits.lean} proves the unit-list cross-check.

\clearpage
\part{Equal Subset Sums and Unequal Progression Covers}\label{part:prog}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\textbf{Part IV in brief.} How much does a complete record of equal sums reveal about the integers being added? For infinitely many \(n\) we construct two lists of \(n\) positive odd integers. All integer relations with coefficients of magnitude at most \(2^{n^{1/4}}\) agree, including every collision between subset sums. A rank-two integer generalized arithmetic progression of volume \(2^{0.51n+o(n)}\) contains the first list. Covering even a fixed positive fraction of the second at rank \(o(\sqrt n)\) requires volume at least \(2^{n-o(n)}\). Both lists have near-equal entries, the same total, exponentially many representations of the midpoint and minimal pairwise additive energy.}}
\bigskip

\section{Which geometry do the equalities determine?}\label{A:sec1}
All logarithms are base two. For a list \(w\) let \(c_w(s)\) count the binary vectors \(x\) with \(w\cdot x=s\), and let \(\Delta_w=\max_s c_w(s)\). A progression of rank \(r\) is a set
\[
 P=\left\{p_0+\sum_{j=1}^r p_j z_j:\ z_j\in\mathbb Z,\ 0\le z_j<L_j\right\},
 \qquad V(P)=\prod_{j=1}^r L_j ,
\]
with integer offset and steps and positive integer lengths. The volume counts parameter choices even when they coincide in value. For example, lengths $2,2$ and equal steps $1,1$ from offset zero give four parameter choices and just three values. The volume remains four. We cover the actual entries of a given list. The additive volume in Freiman, Serra and Spiegel~\cite{FSS} minimizes over Freiman-isomorphic realizations.

\lead{What the relation bound preserves} If \(x,y\in\{0,1\}^n\), then \(z=x-y\) has height \(\|z\|_\infty\le1\). Agreement on relations at height one identifies exactly which two masks collide. More generally, two multisets with multiplicities at most \(\lfloor h\rfloor\) give a difference vector of height at most \(h\). Covering volume concerns the original entries. It can differ even when all these coincidences agree.

\begin{theorem}\label{A:main}
Along an infinite sequence of \(n\), let \(N=2^n\), \(h=2^{n^{1/4}}\). There are strictly increasing lists \(A,B\) of \(n\) positive odd integers of sum \(N\), each entry within \(N/n^2\) of \(N/n\), satisfying the following properties.
\begin{enumerate}
\setlength{\itemsep}{3pt}
\item For every \(z\in\mathbb Z^n\) with \(\|z\|_\infty\le h\), \(A\cdot z=0\) if and only if \(B\cdot z=0\). Corresponding entries agree modulo \(2^{\lfloor0.51n\rfloor}\) and modulo each integer up to \(\sqrt n\).
\item For both lists, \(c_w(N/2)\) and \(\Delta_w\) are \(2^{0.49n+o(n)}\). Different multisets of at most \(\lfloor n/25\rfloor\) entries have distinct sums, allowing repetitions. Thus the number of ordered pair-sum equalities on entries is \(2n^2-n\), while the subset collision count is \(2^{1.49n+o(n)}\).
\item A rank-two progression of volume \(2^{0.51n+o(n)}\) covers \(A\). For each fixed \(\epsilon>0\), every sequence of progressions of rank \(o(\sqrt n)\) covering at least \(\epsilon n\) entries of \(B\) has volume at least \(2^{n-o(n)}\).
\end{enumerate}
\end{theorem}
The construction uses one common random value per item and two choices of labels for groups of items. For a given list of items, the two choices give the same test for equality. They differ in how many short integer combinations their numerical values admit at a larger scale.

\section{One equality test for both lists}\label{A:sec2}
Take \(m\) through large powers of two. Set \(n=m^4\), \(t=m^2\), \(h=2^m\) and partition the indices into \(t\) groups of size \(t\). Write \(g(i)\) for the group of index \(i\). Put
\[
 L=2^{\lfloor0.51n\rfloor},\quad Q=4nhL\,t!,\quad
 M=\left\lfloor\frac{N}{n^4 hQ}\right\rfloor,\quad R=th+1 .
\]
Then \(\log M=0.49n-o(n)\), since \(\log(t!)=O(t\log t)\). Also \(t\log R=O(m^3+m^2\log m)=o(n)\), so \(R^t<M\) eventually.

Choose mutually independent uniform integers \(\xi_i\in[0,L)\) and \(b_g\in[0,M)\). For group labels \(a=(a_g)\) define
\begin{equation}\label{A:weights}
 v_i(a)=Qa_{g(i)}+\xi_i,\qquad
 w_i(a)=\frac Nn+\frac{n v_i(a)-\sum_j v_j(a)}{2}.
\end{equation}
Let \(B=w(b)\). Except with probability at most \((2th+1)^t/M=2^{-0.49n+o(n)}\), there is no nonzero integer vector \(z\) of length \(t\) with \(\|z\|_\infty\le th\) and \(b\cdot z=0\). For each candidate, expose all variables except one with a nonzero coefficient. At most one value works. On this event the \(b_g\) are distinct. Rank them increasingly by \(r_g=0,\ldots,t-1\), set \(a_g=R^{r_g}\), and take \(A=w(a)\).

\lead{Normalization} In either case \(0\le v_i<QM\). Hence
\[
 \left|w_i-\frac Nn\right|<\frac{nQM}{2}\le\frac{N}{2n^3h}.
\]
The correction terms sum to zero. In Section~\ref{A:multiplicity} we ensure \(\sum_i\xi_i\equiv2\pmod4\). As \(4\mid n,Q\) and \(N/n\) is even, this gives odd integer entries. Corresponding entries differ by multiples of \(Q/2\), and the group ranks and within-group values give the same ordering.

\lead{Equality} For \(x\in\{0,\ldots,h\}^n\), the error from \((N/n)\sum_i x_i\) is less than \(N/(2n^2)\). Thus equal sums force equal total coefficients. The centering term in~\eqref{A:weights} cancels, and \(0\le\xi\cdot x<nhL<Q\) separates the low part. Each group total is in \([0,th]\). Base \(R\) separates these totals for \(A\), while the preceding relation bound separates them for \(B\). For either list,
\begin{equation}\label{A:test}
 w\cdot x=w\cdot y\quad\Longleftrightarrow\quad
 \xi\cdot x=\xi\cdot y\quad\text{and}\quad
 \sum_{g(i)=g} x_i=\sum_{g(i)=g} y_i\quad\text{for every }g.
\end{equation}
Splitting a signed vector into positive and negative parts proves the bounded relation claim. For binary vectors this description allows at most
\((t+1)^t(nL+1)=2^{0.51n+o(n)}\) distinct sums.

\section{Many midpoint sums and no short relations}\label{A:sec3}\label{A:multiplicity}
All probability estimates concern the initial independent draws. We shall intersect events only after bounding each failure probability.

\lead{Short relations} For \(u=\lfloor0.08n\rfloor\), every nonzero relation with \(\|z\|_1\le u\) forces \(\xi\cdot z=0\) by~\eqref{A:test}, for large \(n\) with \(u\le h\). There are at most \(2^u\binom{n+u}{u}\) candidates by counting absolute values and then signs. The logarithm of this bound divided by \(n\) is at most
\[
 1.08\log(1.08)-0.08\log(0.08)+0.08+o(1)<0.492
\]
eventually. Each candidate has probability at most \(1/L\). Outside an exponentially small event there is no such relation. Subtracting two multisets of the stated sizes proves their injectivity and, in particular, distinctness of the entries.

\lead{A large central class} Let \(\mathcal F\) be the masks choosing \(t/2\) items in every group, with \(F=|\mathcal F|=\binom{t}{t/2}^t=2^{n-o(n)}\). Let \(Z\) count masks in \(\mathcal F\) for which the selected and unselected sums of the \(\xi_i\) agree at an odd integer. Each such mask splits both lists exactly in half by~\eqref{A:weights} and enforces the parity condition above.

For a fixed mask the two sums are independent and identically distributed. Each has odd mass \(1/2\) on at most \(nL\) values. Cauchy--Schwarz gives \(\mathbb E Z\ge F/(4nL)\). Two masks that are neither equal nor complementary have independent sign rows over the reals. Expose all but two variables in nonsingular columns. At most one ordered pair of values solves both equations. For the at most \(2F\) exceptional pairs one equation suffices. Hence
\[
 \mathbb E Z^2\le F^2/L^2+2F/L\le 2F^2/L^2,\qquad
 \Pr\{Z\ge F/(8nL)\}\ge\frac{1}{128n^2}.
\]
The second inequality uses \(\Pr(Z\ge\mathbb E Z/2)\ge(\mathbb E Z)^2/(4\mathbb E Z^2)\).

\lead{A uniform upper bound} Fix \(v\in[0,nL]\cap\mathbb Z\) and put \(p=t\). A linearly independent ordered \(p\)-tuple of binary masks has probability at most \(L^{-p}\) of having all low sums equal to \(v\), by exposing nonpivot variables. The expected number of such tuples is at most \((2^n/L)^p\). A class of size at least
\(D=(2^n/L)2^{4n/p}\)
contains at least \((D/2)^p\) such tuples for large \(n\). Indeed a span of dimension \(i<p\) contains at most \(2^i\) binary points, by projection onto independent coordinates. Markov's inequality and a union bound over \(v\) give failure probability at most \((nL+1)2^{p-4n}=o(n^{-2})\). By~\eqref{A:test} this bound controls both lists simultaneously.

\section{The difference in progression volume}\label{A:sec4}
For \(A\), set \(\alpha=N/n-\sum_j v_j(a)/2\). Equation~\eqref{A:weights} puts all entries in
\[
 \left\{\alpha+\tfrac{nQ}{2}u+\tfrac n2 v:
         0\le u<R^t,\ 0\le v<L,\quad u,v\in\mathbb Z\right\}.
\]
Its volume \(R^tL\) has logarithm \(0.51n+o(n)\).

\begin{lemma}\label{A:large}
With failure probability \(o(n^{-2})\), for every \(1\le s\le t\) and every choice of \(s\) indices from distinct groups, their raw values \(v_i(b)\) have no nonzero integer relation of height at most
\(D_s=\lfloor(ML)^{1/s}/n^6\rfloor\).
\end{lemma}
\begin{proof}
The selected raw values are independent and uniform on the same set of \(ML\) distinct integers, since \(Q>L\). One relation costs at most \(1/(ML)\) in probability. The \(D_s\) tend to infinity uniformly since \(\log(ML)=n-o(n)\) and \(s\le\sqrt n\). Summing the bounds gives
\[
 \sum_{s=1}^{t}\frac{n^s(2D_s+1)^s}{ML}
 \le\sum_{s=1}^t(3/n^5)^s=o(n^{-2}).
\]
\end{proof}

Suppose a rank-\(r\) progression of volume \(V\) covers at least \(\epsilon n\) entries of \(B\). They meet \(s\ge\epsilon t\) groups. Choose one covered index from each of these groups. Undo the affine translation and scaling in~\eqref{A:weights} to cover the selected raw values by a progression with the same lengths. The transformed steps may be real. Counting parameter choices is still valid.

By Lemma~\ref{A:large} their \((D_s+1)^s\) sums with each coefficient in \(\{0,\ldots,D_s\}\) are distinct. In the progression representation, the offset has at most \(sD_s+1\) possible coefficients. The \(j\)-th step has at most \(sD_s(L_j-1)+1\) coefficients. Therefore
\[
 (D_s+1)^s\le (sD_s+1)^{r+1}V.
\]
The left logarithm is at least \(\log(ML)-6s\log n=n-o(n)\). For \(r=o(t)\), the loss is at most
\((r+1)(\log(s+1)+\log(ML)/s)=o(n)\).
This proves the lower bound simultaneously for any fixed fraction and admissible rank sequence.

\lead{Completing the proof} All failure probabilities together are \(o(n^{-2})\), while the central event has probability at least \(1/(128n^2)\). On their common success,
\(F/(8nL)\le c_w(N/2)\le\Delta_w\le D\).
Thus both exponents are \(0.49n+o(n)\). If \(S\) is the number of distinct sums, then
\(2^{2n}/S\le\sum_v c_w(v)^2\le2^n\Delta_w\), giving exponent \(1.49n+o(n)\). Pair sums have only their forced permutations, giving \(n+2n(n-1)\) ordered quadruples. This finishes Theorem~\ref{A:main}.\hfill\(\square\)

\section{What the separation implies}\label{A:sec5}
\lead{Sharp endpoints for a full cover} Both lists have at least \(2^n/\Delta_w=2^{0.51n-o(n)}\) distinct subset sums. A progression covering a full list permits at most \((n+1)^{r+1}V\) subset sums by the same offset and step count. For \(r=o(\sqrt n)\) this forces \(\log V\ge0.51n-o(n)\), matching the construction of \(A\). The interval from 1 to \(N\) gives an upper exponent of one for \(B\). Thus both endpoints are attained for the same equality data.

\lead{Why the distinction survives extra information} The shared relation test determines the entire partition of binary masks by equality, so it also determines the multiset of fiber sizes and every R\'enyi entropy of the uniform subset-sum law. The actual labels of the fibers may differ. The full integer kernels cannot coincide. Indeed \(A_i e_j-A_j e_i\) belongs to the first kernel for every \(i,j\). Equality of the kernels would imply proportional lists, and equal totals would make them identical.

\lead{Relation to inverse theorems} Tao and Vu~\cite{TV} and Nguyen and Vu~\cite{NV} relate high concentration to progression structure. In particular, Theorem 2.5 of the preprint version of~\cite{NV} assumes concentration at least \(n^{-C}\) for fixed \(C\). The largest atom here is \(2^{-0.51n+o(n)}\). Passing from binary variables to random signs only translates and rescales the distribution. The example lies outside that hypothesis.

Carpenter, Defant and Kravitz~\cite{CDK} treat sets with at most \(Cn^2\) subset sums, among other regimes. Here even the smaller support bound grows exponentially. Li~\cite{Li} compares entropies of weighted Bernoulli sums. Our two laws have matching entropy data by construction, yet their numerical entries have very different covers.

\section{What Lean proves about Part IV}
 The Lean 4.19.0 declaration \texttt{Scope18.paper14} uses an alternative proof. Its first part covers \(m=2^j,\ j\ge12\). In our notation, the field \texttt{Separation.large} bounds the log volume of every integer box covering \(S\), with \(|S|>1\) and \(d|S|\ge n\), from below by
\[
 n-9mt-(2d+1)t(r+1).
\]
Choosing an integer \(d\ge1/\epsilon\) gives the simultaneous lower bound since \(t=\sqrt n\) and \(mt=n^{3/4}\). The upper box has log volume at most \(\lfloor0.51n\rfloor+3mt\). The supplementary file \texttt{FiveReal.lean} gives the same lower bound with arbitrary real steps and offset. The lengths and indices remain integral. Only the decoding map of the finite parameter count needs a real codomain. Injectivity of the cast from integers into the reals preserves the count. The theorems \texttt{mainReal} and \texttt{ratesReal} give the finite and eventual statements, including the integer upper cover.

\clearpage
\appendix
\part*{Appendices}
\addcontentsline{toc}{part}{Appendices}

\section{Computations}\label{app:checks}
The proofs in Parts~I--IV do not depend on computation, with one exception that is stated in Part~II: the finite certificate for Lemma~\ref{J:filtered} and the finite check at the target \(228234\) are verified by exact rational arithmetic. The programs listed here are supplied as ancillary files. They are of two kinds.

\lead{Exact scripts of the project} These scripts use only integer and rational arithmetic. For Part~II they enumerate the fourteen-item list and its neighbours for 21 tail lengths (400{,}384 aggregated cases), confirm that the nearest attainable sums are \(228232\) and \(228236\) with \(6643\) subsets below and \(9741\) above, verify the 120 multiplication identities of \texttt{Head16.json} coefficient by coefficient, check the signs of the scalar threshold at the three targets and on both sides of a rational bracket of the transition, and compute by exact elimination the inertia of the two moment blocks at \(228234\) (sizes 106 and 470, positive indices 31 and 55; 4944 equation tests). For Part~I they compare the signed bounds with complete levels on 17{,}876 small cases. One further script repeats finite checks for all four parts. All of them were run again for this version and passed.

\lead{Independent checks written for this version} These were written from the statements of the theorems, without using the project's programs.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item \emph{Part~I.} A direct semidefinite test for the existence of a refutation of a given degree was run on 29 random instances with a complete gap (\(3\le n\le6\), every position \(j\)) and on 42 random missing targets without any assumption (\(3\le n\le5\)). The computed degree agreed with Theorem~\ref{G:gap} in all 29 cases, and the top degree \(n+1\) occurred exactly in the cases allowed by Theorem~\ref{G:max}. The examples of Section~\ref{G:sec6} were reproduced: degrees six and eight for the weights \(30,\ldots,36\) with targets \(50\) and \(80\), and degree six for \((1,15,16,17,18,19)\) with target \(21\).
\item \emph{Part~II.} The list was rebuilt from the five rows and the edge order of \(K_5\); it equals the fourteen integers of the example. The identities \(T_0=99984+25650(2q-1)=228234\), the six patterns, the count of twelve sign vectors in the kernel of the five rows, the values \(72,24,24,24,24,-24\), the root \(d^*=\sqrt{688-32\sqrt6}-24\approx0.69041\) of the threshold function and \(T^*=T_0-d^*/2\approx228233.654795\) were recomputed. A floating-point semidefinite test on all fourteen items confirmed that no refutation of degree four or five exists at \(228233\). It cannot decide the degrees six and eight, because the two targets differ by a relative amount of \(4\cdot10^{-6}\); for these the exact scripts and the Lean proof are the evidence.
\item \emph{Part~III.} All \(4096\) local assignments were enumerated: exactly 256 have \(D=1\) and none of them satisfies the three rows. For \((k,r)\in\{(2,3),(3,4),(3,7),(4,9)\}\) both packed equalities were built explicitly; all weights are positive, every residual is smaller than its radix in absolute value, and the restriction used for the lower bound gives \(P(Y-\alpha)\) with \(k<\alpha<k+1\).
\item \emph{Part~IV.} A miniature of the construction (up to eight items, heights one to three) was enumerated in full, up to 390{,}625 coefficient vectors per instance. In every instance the two lists differ, have the same relations, and the relations are exactly those predicted by~\eqref{A:test}.
\end{itemize}
These computations test the statements at small sizes. The theorems of Parts~III and~IV are asymptotic and cannot be tested in this way; there the checks concern the finite identities only.

\section{Verification status and use of AI tools}\label{app:status}
This section states, for the whole paper, what has been checked and how.

\lead{Written proofs} Every statement is proved in the text or attributed to a cited source. The proofs were developed in many rounds of drafting and adversarial checking. For this consolidated version the four parts were read in full, the cross-references were rebuilt and the computations of Appendix~\ref{app:checks} were carried out. The results have not been refereed.

\lead{Formal verification} A Lean~4 development accompanies the paper. In contrast to many formalization efforts that cover only auxiliary lemmas, here the principal declarations state main results of the four parts. Their definitions were compared with the text: a refutation of degree \(D\) in Lean is an identity \(-1=\sum_i s_i^2+g\,v\) on the Boolean cube with \(\deg s_i\le\lfloor D/2\rfloor\) and \(\deg v\le D-1\), and the exact degree is the least such \(D\), as in Section~\ref{sec:guide}.

The development (440 modules, Lean~4.19.0, Mathlib~v4.19.0) was rebuilt from its sources for this version on 24~December 2026, with warnings treated as errors. The compiled files are identical, byte for byte, to those recorded by the project. All 440 modules were then replayed in Lean's kernel at trust level zero: 6251 distinct theorems were checked and none skipped. The 287 indexed declarations, which include those in the table, depend only on the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; the sources contain no \texttt{sorry} and no added axioms. The 79 most recent modules, which contain the declarations in the namespaces \texttt{Eleven} and \texttt{RoundFive}, were also accepted by \texttt{lean4lean}, an independent implementation of the Lean kernel (1039 theorem records). The older modules were not rechecked with it.

\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{0.75cm}p{5.5cm}p{8.3cm}@{}}
\toprule
Part & Lean declaration & What it states\\
\midrule
I & \texttt{Scope18.paper07} & Theorems~\ref{G:max} and~\ref{G:gap} for positive real weights and \(n\ge2\)\\
I & \texttt{RoundFive.endpoint\_degree} & The exact degree from two extremal sets, with ties allowed\\
II & \texttt{Scope18.paper16} & The fourteen-item example: equal comparisons at \(228233\) and \(228234\), degrees six and eight\\
II & \texttt{Eleven.family} & For \(q\ge3\) and \(n\ge2q+8\): an integer list of length \(n\), the two neighbouring sums, and the degree rule for every real target strictly between them\\
II & \texttt{Eleven.adjacent} & The three neighbouring integer targets\\
III & \texttt{PackProof.order\_gap} & Degree exactly \(2k+4\) in the original order and a refutation of degree eight in the moved order, for \(r\ge2k+3\)\\
III & \texttt{Part19.corrected\_claim} & One infinite family with both degree statements, the listing lengths and the tree lower bounds; the special cases of interpolation that are needed are proved inside Lean\\
III & \texttt{RoundFive.fractional\_count} & Degree \(2k+4\) of the unit-weight equation with a target strictly between \(k\) and \(k+1\)\\
IV & \texttt{Scope18.paper14} & Existence of the two lists for \(m=2^j\), \(j\ge12\), with all listed properties, by an alternative proof\\
IV & \texttt{RoundFive.Progressions\allowbreak.mainReal} & The same lower bound for progressions with real steps and offset\\
\bottomrule
\end{tabular}
\end{center}

\noindent What Lean does \emph{not} cover: in Part~II, the obstruction for signed groupings and the persistence under perturbation (Section~\ref{J:perturb}) are written proofs only. In Part~III, the written proof of the tree bound cites published theorems, while the Lean proof takes a different route; the two should be assessed separately, and the constant in the exponent is not claimed to be the same. In Part~IV the Lean proof is not a transcription of the proof in the text. A machine-checked statement is only as good as its formulation; the statements are short and are printed in full in the ancillary record \texttt{lean\_statements.txt}. These are machine checks run on one machine. They are not a third-party review.

\lead{Use of AI tools} The author directed the research, chose the questions, requested and reviewed revisions, and takes responsibility for the content. Proof ideas, constructions, program code, exact checks, the Lean development and drafts were produced in interaction with OpenAI ChatGPT and Codex. Anthropic's Claude and Google's Gemini contributed mathematical ideas and checked arguments. Claude was also used to rebuild and replay the Lean development independently, to write the independent checks of Appendix~\ref{app:checks}, to verify the cited references, and to prepare the exposition of this consolidated version. AI-assisted readings and checks are not independent peer review. Final author review of this version is pending.

\end{document}